\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Prescribing joinings and Möbius correlations in strictly ergodic models},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\N}{\mathbb N}

\newcommand{\ind}{\mathbf 1}

\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\cL}{\mathcal L}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ra}{\longrightarrow}
\newcommand{\HH}{\mathsf H}

\newcommand{\id}{\mathrm{id}}

\newcommand{\cG}{\mathcal G}
\newcommand{\cC}{\mathcal C}

\newcommand{\cW}{\mathcal W}

\newcommand{\Tt}{\widehat T}
\newcommand{\hOm}{\widehat\Omega}
\newcommand{\hm}{\widehat m}

\newcommand{\ww}{\boldsymbol w}
\newcommand{\cb}{C_{\rho}}

\newcommand{\UL}{\mathsf U}
\newcommand{\LL}{\mathsf L}
\newcommand{\Jr}{J_{\cA}}

\begin{document}
\begin{center}
{\LARGE\bfseries Prescribing joinings and M\"obius correlations\\[3pt]
in strictly ergodic models\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Fix an ergodic probability preserving transformation of entropy
$h$. In a strictly ergodic model let $L$ be the supremum of
convergent M\"obius correlations on single orbits, with real
continuous observations bounded by one. Let $U$ allow upper
limits with varying origins. We obtain every pair
$0\le L\le U\le C(h)$, where $C(h)$ is the sharp entropy
bound for signed squarefree integers. For example, all
convergent correlations can have limit zero while a single
orbit admits subsequential correlations arbitrarily close to
$C(h)$ as the observation varies. The result includes noninvertible transformations
and answers questions of Downarowicz and Serafin and of
El Abdalaoui, Ku\l aga-Przymus, Lema\'nczyk and de la Rue.
The arithmetic input is Vojdanovski's ordinary Chowla theorem.

The main construction prescribes which invariant joinings can
occur above a given generic point. Choose a factor of the natural
extension whose relative future tail for every finite partition
reduces to that factor. We obtain
exactly the joinings that are conditionally independent over the
chosen factor. A measurable coding removes exceptional intervals
at a sequence of lengths. Into the same coding we insert words
sampled from the desired joinings. This permits uniform upper
bounds and the realization of all the prescribed limits in a
single minimal system. We also treat asymptotically invariant
weights and show why the model must depend on the given points.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.35em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{How much can the model change?}\label{sec:intro}

Let $\lambda(n)=(-1)^{\Omega(n)}$, with prime factors counted
with multiplicity. The Liouville function has the word
frequencies of a sequence of independent fair signs, by
Vojdanovski's theorem \cite{V}. In the two-sided shift with that
probability law there is an immediate way to obtain correlation
one. Read the zeroth coordinate of the point with coordinate $i$ equal to
$\lambda(i+1)$ for $i\ge0$. Even the joint law is easy to
describe. It is the diagonal joining of the fair shift with itself.

This shift is far from uniquely ergodic. Replace it by a minimal
compact system with a unique invariant probability, isomorphic
in measure to the same fair shift. Can we still see the diagonal
joining above $\lambda$? An isomorphism need only be defined
almost everywhere, and our first coordinate is one particular
point. Also, if a continuous observable on a minimal system were
to output $\lambda$ exactly, its image would contain the full
shift and could not be minimal.

We will construct one such model where the diagonal joining is
visible in measure, another where the only possible joining above
$\lambda$ is the product, and models where every
convergent correlation has limit zero although correlations
arbitrarily close to one occur along subsequences. The construction works for any
ergodic transformation. The same phenomenon for the M\"obius
function $\mu$ is the subject of questions in \cite{DS2,EKLR2}.

\subsection{One orbit and one observable}

A system $(Y,S)$ is a nonempty compact metric space with a
continuous map to itself. It is \emph{strictly ergodic} if it is
minimal and uniquely ergodic. A model of a probability preserving
transformation $(\Omega,m,T)$ will mean a uniquely ergodic
system with an isomorphism in measure from $T$ to its unique law
$\kappa$. All probability spaces in the measure theoretic
statements are standard. An isomorphism of endomorphisms
intertwines the original forward maps modulo null sets. We
specify when the model map is required to be a homeomorphism.

Write $C_1(Y)$ for the real continuous functions with values
in $[-1,1]$. For a real sequence $a$ bounded by one put
\[
        B_N(a,f,y)=\frac1N\sum_{n=1}^N a(n)f(S^{n-1}y).
\]
Consider two numbers associated with a given model,
\begin{align}
 \LL_a(Y)&=\sup\left\{\lim_{N\to\infty}B_N(a,f,y):
       f\in C_1(Y),\ y\in Y,\ \text{the limit exists}\right\},
                                                    \label{eq:L}\\
 \UL_a(Y)&=\sup_{f\in C_1(Y)}\limsup_{N\to\infty}
                  \sup_{y\in Y}|B_N(a,f,y)|.        \label{eq:U}
\end{align}
The lower score permits a single orbit for all lengths. For
the upper score one can select a new starting point for each
length. In both cases the observable is fixed during the limit.
For strictly ergodic systems $S$ is onto, so that starting at
$Sy$ would give the same two numbers.

The cost of a mean $v$ in fair signs, in nats per sign, is
\[
 I(v)=\frac{1+v}{2}\log(1+v)+\frac{1-v}{2}\log(1-v)
                       \qquad(0\le v\le1).
\]
We set $0\log 0=0$ and use the increasing inverse on
$[0,\log2]$. For $0<\rho\le1$ define
\begin{equation}\label{eq:cost}
              \cb(t)=\rho I^{-1}\big(\min\{t/\rho,\log2\}\big),
              \qquad 0\le t\le\infty .
\end{equation}
A density $\rho$ of active sites gives $t/\rho$ nats per
active site and contributes at most $\rho$ to the average.

\begin{thm}\label{th:main}
Let $T$ be ergodic of entropy $h$, possibly infinite. For
each $0\le t_0\le t_1\le h$ there is a strictly ergodic
model $Y$ of $T$ for which
\begin{equation}\label{eq:main}
                  \LL_a(Y)=\cb(t_0),\qquad \UL_a(Y)=\cb(t_1)
\end{equation}
simultaneously for the following sequences and densities,
\[
\begin{array}{ll}
       a(n)=\mu(n),& \rho=6/\pi^2,\\
       a(n)=\lambda(n),& \rho=1,\\
       a(n)=\lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2),
                                                       & \rho=1 .
\end{array}
\]
Whenever one of these two suprema is positive, no fixed
$f\in C_1(Y)$ attains it. For each $f\in C_1(Y)$,
\[
 \max_{\substack{y\in Y\\ B_N(a,f,y)\ {\rm converges}}}
        \left|\lim_N B_N(a,f,y)\right|
              =\liminf_{N\to\infty}\max_{y\in Y}|B_N(a,f,y)|.
\] Moreover one point $y_*$
simultaneously satisfies, for all $f$ and all three sequences,
\[
 \limsup_N |B_N(a,f,y_*)|
                      =\limsup_N\sup_y |B_N(a,f,y)|.
\]
On every model of $T$ the two scores are at most $\cb(h)$.

All assertions hold with the same models for averages on
$U<n\le V$, with weights $1/n$ divided by their sum, as
$V/U\to\infty$ with real $1\le U<V$. One may require each
limit in \eqref{eq:L} to exist and agree in both schemes.
If $T$ is an automorphism one can take $S$ invertible. If also
$T$ is aperiodic with $h<\infty$, one can take $Y$ to be a
two-sided subshift on any $b$ letters with $\log b>h$. This
strict inequality is necessary.
\end{thm}

For each sequence separately the possible pairs form the full
triangle $0\le \LL\le\UL\le\cb(h)$. For instance,
take $h\ge I(1/2)=0.130812\ldots$, $t_0=0$ and
$t_1=I(1/2)$. For the four-sign product this gives
$\LL=0$ and $\UL=1/2$. Every convergent correlation has
limit zero, since we can also negate the test. Yet on one
orbit there are tests with subsequential limits arbitrarily
close to $1/2$. In particular this model is not disjoint
from the sequence in the sense of convergence to zero at
every point. Uniform convergence to zero for each continuous
test occurs at $t_1=0$.

At $t_0=t_1=h$ both suprema coincide with the value obtainable
by restarting orbits on successive intervals of growing
lengths \cite[Theorem~1.1]{Pouly}.

\subsection{The questions about M\"obius disjointness}

Downarowicz and Serafin constructed subshifts of entropy close
to the full entropy of a prescribed alphabet, uniformly
uncorrelated to a given aperiodic sequence in their sense
\cite{DS1,DS2}. Their second construction is strictly ergodic.
At the end of Section~2 of \cite{DS2} they ask whether every
positive entropy ergodic system has a strictly ergodic model
correlating with M\"obius, their possibility (2). They also
ask whether every ergodic system has a strictly ergodic model
uncorrelated to M\"obius. The two choices $t_0=t_1=h$
and $t_0=t_1=0$ in Theorem~\ref{th:main} give affirmative
answers to both questions. In particular M\"obius disjointness
does not transfer from one uniquely ergodic model to all others,
and no positive entropy ergodic system has all its uniquely
ergodic models M\"obius disjoint. These are negative answers to
Questions~3 and~13 of \cite{EKLR2}. The latter also holds for
Liouville.

For the existence of strict models alone, see the
Jewett--Krieger theorem as presented in \cite{JK} and
Rosenthal's treatment of noninvertible transformations
\cite{Rosenthal}. Our argument constructs the coding
directly, including the one-sided constraint.

There is a distinction here between minimal models and systems
carrying additional orbits outside the support of their only
invariant probability. The lifting of joinings by orbit pieces
and the construction of uniquely ergodic systems from such pieces
in \cite[Theorems~2.1 and~2.4]{GLR}, attributed there
to \cite{KKLR,ELR2}, already give a route to
correlation in the latter class. In particular, given a
uniquely ergodic model and a nonzero joining integral, the
lifted pieces can be included in a uniquely ergodic system
isomorphic in measure to that model. Together with the
existence of a nonzero joining integral at positive entropy,
this already yields the negative answer to Question~13
when minimality is dropped. In combination with the examples
of \cite{DS2} it also gives a counterexample in Question~3.
We obtain both behaviours \emph{inside the support} in
every positive entropy class. We also prescribe the largest
limiting and subsequential values separately. For transfers
of orthogonality across classes under stronger hypotheses
see \cite{ADKL}, and for zero entropy see \cite{KKLR}.

An orbit restart is a different freedom. At positive entropy
the model with $t_1=0$ has zero uniform score, while restarting on a
suitable sequence of intervals in that model gives a positive score
by \cite[Theorem~1.1]{Pouly}. Thus our zero score has no
implication of the strong MOMO property of \cite{EKLR2}.

\subsection{Where the two parameters enter}

Choose an invariant factor of entropy $t$ in the natural
extension of $T$. We will arrange that all dependence on the
first coordinate of a joining passes through this factor.
At the same time we will be able to realize \emph{every} joining
of the first coordinate with the factor. The factor may have
no topological realization as a factor of the model we build.
Alternating between two nested factors will separate
convergent scores from subsequential ones. The freedom to
use a factor of the natural extension matters even for the one-sided fair shift, whose
invertible factors have entropy zero.

Section~\ref{sec:joinings} states the joining theorem and
Section~\ref{sec:arith} computes the scores, assuming the
two-factor version proved in Section~\ref{sec:alternate}.
The construction occupies Sections~\ref{sec:plan}--\ref{sec:weights}.
Section~\ref{sec:alphabet} treats the size of the alphabet
and tests over all models. Section~\ref{sec:avoid} reverses
the order of the choices. In
particular, the list of points above which one wants to
realize joinings must be chosen with care. Even a countable
collection of models fixed in advance can miss the same
joining over some generic point.

\section{Which joint laws can occur?}\label{sec:joinings}

\subsection{Conditioning in the natural extension}

A joining of two invariant probabilities is an invariant
probability on the product with the specified marginals. Write
$J(\nu,m)$ for their joinings. Use the natural extension
$(\hOm,\hm,\Tt)$ of $(\Omega,m,T)$, with coordinates
$\omega_i$, $i\in\Z$, satisfying $T\omega_i=\omega_{i+1}$.
A point of the original space is read at time zero. The
natural extension is ergodic when the original law is, and
has the same entropy. Indeed finite partitions can be
approximated in measure by ones read from a single sufficiently
early coordinate, and the same approximation for functions
gives the ergodicity assertion by the mean ergodic theorem.
The extension of a joining $\theta$ gives a joining
$\widehat\theta$ of the natural extensions. It is the unique
invariant lift, since every finite set of coordinates is
determined by the earliest one.

Let $\cA$ be a completed invariant sub-$\sigma$-field on
$\hOm$, with $\Tt^{-1}\cA=\cA$. We use the condition
\begin{equation}\label{eq:tail}
    \bigcap_{d\ge1}
        \left(\cA\vee\bigvee_{i\ge d}\Tt^{-i}\cC\right)=\cA
                    \quad\bmod 0
       \quad\text{for every finite partition }\cC\text{ of }\hOm .
\end{equation}
This is the relative tail condition. In particular it holds for
the whole $\sigma$-field. We prove below that it can be imposed
at each entropy between zero and $h(T)$.

For a compact system $(Z,D)$ with invariant law $\nu$, put
$\theta\in\Jr(\nu,m)$ if $\theta\in J(\nu,m)$ and
\begin{equation}\label{eq:relative}
 \int A(\widehat z)g(\widehat\omega)\dd\widehat\theta
   =\int A(\widehat z)
       \E_{\hm}(g\mid\cA)(\widehat\omega)\dd\widehat\theta
\end{equation}
for all bounded measurable functions on the two extensions.
In words, first join the natural extension of $\nu$ with
the factor $\cA$ in any invariant way. Then sample the
second system conditionally on that factor,
independently of the first system. The resulting measure is
invariant by equivariance of conditional laws, or equivalently
by testing against products in \eqref{eq:relative}. Project
to time zero. Conversely \eqref{eq:relative} determines the
lift from the joining with $\cA$. Under a model isomorphism
$\Phi:\Omega\to Y$ we use the notation $\Phi_*\theta$ for
$(\id\times\Phi)_*\theta$. The isomorphism lifts to the natural
extensions by acting on coordinates.

\subsection{A model chosen after the points}

For probabilities $w_j$ on $\N_0=\{0,1,\ldots\}$ extend by
zero to negative indices. A \emph{Reiter sequence}
$\ww=(w_j)$ satisfies
\begin{equation}\label{eq:reiter}
              \delta(w_j):=\sum_{i\in\Z}
                         |w_j(i+1)-w_j(i)|\ra0 .
\end{equation}
One example is the sequence of uniform weights on $[0,N)$.
Another uses the uniform weights on arbitrary finite
F{\o}lner sets. All intervals of integer indices in the
construction are half open unless otherwise indicated. Put
\[
   e_j^{\ww}(z)=\sum_{i\ge0}w_j(i)\delta_{D^iz},\qquad
   V_{\ww}(z)=\{\text{subsequential limits of } e_j^{\ww}(z)\}.
\]
For a pair of points use the product map. Limits are taken
in the weak topology. They are invariant by \eqref{eq:reiter}.
Write $V(z)$ for the prefix version. A point is
$\ww$-generic for $\nu$ if $e_j^{\ww}(z)\to\nu$. Without a
qualifier genericity refers to prefixes.

\begin{thm}\label{th:joining}
Let $T$ be aperiodic and ergodic, and suppose \eqref{eq:tail}
holds. One can impose the following three requirements, for
separately prescribed countable lists of data, in a single
strictly ergodic model $(Y,S,\kappa,\Phi)$ of $T$.
\begin{enumerate}
\item\label{it:upper}
For each given point $z$ in a compact system $(Z,D)$,
every limit of
\begin{equation}\label{eq:shifted}
           \frac1N\sum_{i=0}^{N-1}
                 \delta_{(D^{a_N+i}z,S^iy_N)}
\end{equation}
has the form $\Phi_*\theta$ with
$\theta\in\Jr(\nu,m)$, where $\nu$ is the first marginal.
Here $y_N$ may vary arbitrarily, and one can take any integers
$0\le a_N\le\exp(N^\beta)$ for any fixed $0<\beta<1$.
The same restriction on the laws holds with $a_N=0$ on the
harmonic windows of Theorem~\ref{th:main}, using $i=n-1$.
\item\label{it:generic}
For each given $(Z,D,z,\ww,\nu)$ with $z$ $\ww$-generic for
$\nu$, and every $\theta\in\Jr(\nu,m)$, some $y\in Y$ satisfies
\begin{equation}\label{eq:whole}
                  e_j^{\ww}(z,y)\ra\Phi_*\theta .
\end{equation}
At each entry one may give a family of points $z$ instead of
one, provided $e_j^{\ww}(z)\to\nu$ uniformly in the family.
The point $y$ can depend on $z,\ww$ and $\theta$.
\item\label{it:many}
For the third list of data $(Z,D,z,\ww)$ there is a
\emph{single} $y_*\in Y$ for which, simultaneously,
\begin{equation}\label{eq:many}
              V_{\ww}(z,y_*)\ \supset\
              \bigcup_{\nu\in V_{\ww}(z)}
                        \Phi_*\Jr(\nu,m).
\end{equation}
No genericity is assumed here. The subsequence may depend on
the entry and the joining.
\end{enumerate}
\end{thm}

In particular, list a single generic point $z$ in both
\ref{it:upper} and \ref{it:generic} for the prefix averages.
Keep the first origin fixed at $z$. The joint limits
possible by varying only the second origin at each length
are exactly the ones obtainable as full limits along one
orbit. If $z$ is also in \ref{it:many}, the same set is
the set of subsequential limits for one choice of $y_*$.
For a point without genericity, listing it in \ref{it:upper}
and \ref{it:many} gives equality in \eqref{eq:many} for
prefixes with the first origin fixed. We do not assert \ref{it:upper} for arbitrary Reiter
sequences.

For the whole $\sigma$-field, \ref{it:generic} realizes all
joinings. One can prescribe all points of any given uniquely
ergodic system for a fixed Reiter sequence. Indeed any weak
limit with varying origins is invariant. One may instead
prescribe a full measure set of points for a given ergodic
law and prefixes, with every joining allowed at each point.
Apply Egorov's theorem in a metric for weak convergence and
use countably many sets. Section~\ref{sec:avoid} explains
the limitation on passing to every generic point.

For earlier lifting results in shifts see \cite{CDS,DW}
and the historical account in \cite{D}. Theorem~\ref{th:joining}
allows the second measured system to be prescribed, including
its entropy and its isomorphism class. The topological model
is constructed as part of the lifting.

The aperiodicity assumption matters for lifting. On the
two-cycle, consider a sequence of alternating signs whose
phase relative to $(-1)^i$ is reversed on consecutive
intervals of lengths $2,4,6,\ldots$. It is generic for the
cycle law. The phase has mean zero, since alternating sums
of the first $k$ lengths are $O(k)$, as is the last incomplete
length. Neither orbit of the cycle gives the diagonal joining,
even along a subsequence. Every strict model of that law is
a two-cycle by full support.

\subsection{The choice of the factor}

We record the entropy fact used for the interpolation. We take
factors modulo null sets, so all inclusions below are in the
probability algebra. For a finite partition $\beta$ write
$\beta^n=\bigvee_{i=0}^{n-1}\Tt^{-i}\beta$ and
$h(\beta\mid\cA)=\lim_n n^{-1}\HH(\beta^n\mid\cA)$, with
$\HH$ denoting Shannon entropy.

\begin{lem}\label{lem:choose}
For each $0\le t\le h(T)$ there is a factor $\cA$ of
$(\hOm,\hm,\Tt)$ of entropy $t$ satisfying \eqref{eq:tail}.
At $t=0$ one can use the Pinsker factor and at $t=h(T)$
one can use the whole system.
\end{lem}

\begin{proof}
Take the whole system if $t=h(T)$. Otherwise $t$ is finite.
For $t>0$ start with a Bernoulli factor of entropy $t$ by
Sinai's theorem \cite{Sinai}. See
\cite[Theorem~1.1 and p.~3]{Seward} with group $\Z$,
for which Rokhlin entropy agrees with Kolmogorov--Sinai
entropy on free ergodic actions. A finite alphabet law of
any prescribed finite entropy is available by continuity.
The action on the extension is free almost surely, since it is
ergodic and of positive entropy. For $t=0$ start with the
trivial factor.

Extend the chosen factor to one maximal by inclusion at the
same entropy. For a chain, the factor generated by its union
still has entropy $t$. Each of its finite partitions can be
approximated arbitrarily well by a partition of a single
member of the chain. The entropy rates differ by at most the
sum of the conditional entropies of each partition given the
other, by the chain rule. This proves the chain condition for
Zorn's lemma. At zero entropy the maximal factor is the
Pinsker factor, since the join of two zero entropy factors
has zero entropy.

For clarity, the addition identity we use is
\begin{equation}\label{eq:add}
 h(\cA\vee\sigma(\Tt^i\beta:i\in\Z))
                       = h(\cA)+h(\beta\mid\cA).
\end{equation}
The lower bound follows by adjoining $\beta$ to a partition
of $\cA$ and conditioning the second name on all of $\cA$.
For the upper bound take increasing finite partitions $\alpha_l$
generating $\cA$. Split a long $\beta$-name conditioned on the
$\alpha_l$-name into blocks of length $b$ and drop the
conditioning outside each block. Thus
$h(\alpha_l\vee\beta)\le h(\cA)+
b^{-1}\HH(\beta^b\mid\alpha_l^b)$. Take $l\to\infty$ and then
$b\to\infty$. The left side tends to the entropy of the join
by approximation with finite windows.

Fix $\cC$, and let $\cG_d$ be the field inside the intersection
in \eqref{eq:tail}. If $\beta$ belongs to the intersection,
so do all its translates. Since
$\HH(\cC^n\mid\cG_n)=nh(\cC\mid\cA)$ by the chain rule
(the conditional entropy of one letter given $\cA$ and
the next $r$ letters decreases to the rate as $r\to\infty$), we have
\[
 \HH((\beta\vee\cC)^n\mid\cA)\ge
        \HH(\beta^n\mid\cA)+nh(\cC\mid\cA).
\]
The conditional rate on the left is $h(\cC\mid\cA)$ by
\eqref{eq:add}, because $\beta$ is measurable in the factor
generated by $\cC$ and $\cA$. Hence $h(\beta\mid\cA)=0$.
A second application of \eqref{eq:add} and maximality put
$\beta$ in $\cA$, proving \eqref{eq:tail}.
\end{proof}

\section{The correlation interval}\label{sec:arith}

We derive Theorem~\ref{th:main} from
the two-factor version of Theorem~\ref{th:joining}
(Theorem~\ref{th:alternate}), leaving the alphabet assertion to
Section~\ref{sec:alphabet}. The cost \eqref{eq:cost} and the
coupling argument are special cases of the formulas for
stationary amplitudes in \cite[Sections~3--9]{Pouly}. We give
a proof for signs using random linear maps. It also identifies
what equality would require on unusually long words.

\subsection{The input from Chowla correlations}

Use the left shift on $\{-1,0,1\}^{\Z}$ and extend the
sequence $a$ arbitrarily to a point $z$ with $z_i=a(i+1)$ for
$i\ge0$. For all three sequences the law of this point on
prefixes is that of
\begin{equation}\label{eq:source}
                       A_i=M_i\xi_i .
\end{equation}
The $\xi_i$ are independent fair signs, independent of the
stationary ergodic process $M$ in $\{0,1\}^{\Z}$ of mean
$\rho$. For Liouville and the four-sign product $M$ is
identically one. For M\"obius it is the squarefree mask,
\[
        M_i=\ind_{\{R_p+i\ne0\bmod p^2\ \text{for every prime }p\}},
\]
where the residues $R_p$ are independent and uniform modulo
$p^2$. Adding one to the residues is ergodic by the Chinese
remainder theorem on finite projections. The mean is
$\prod_p(1-p^{-2})=6/\pi^2$. The law \eqref{eq:source} is
ergodic since the independent sign shift is mixing.

Here are the details of the reduction. The fixed affine
Liouville correlations of \cite[Theorem~1]{V} vanish on
each progression of starts when the positive-slope forms have
distinct roots. One substitutes the progression in the forms.
In a product of distinct shifts of the four-sign sequence,
use $\lambda(3n)\lambda(3n+3)=\lambda(n)\lambda(n+1)$ to
write each term with offsets $0,1,2,3$ at slope three.
Cancel equal offsets in pairs. The smallest of all the
offsets occurs just once. This gives the required vanishing,
as for the ordinary shifts of $\lambda$.

For $\mu$ multiply $\lambda$ by the squarefree indicator.
The test on a finite set of primes is periodic. At a fixed
shift the upper density of the error from primes $p>P$ is at
most $\sum_{p>P}p^{-2}$ by counting positive multiples of
$p^2$. Thus even with prescribed mask tests all nonempty
products of the signs at distinct sites have mean zero.
Expanding the sign indicators gives \eqref{eq:source}. See
\cite{ELR,EKLR1} for the dynamical mask and the passage from
Chowla to a signed law. The only number theoretic input beyond
the elementary densities is the fixed-form cancellation just
stated. The entropy and model theorems can be read independently
of it.

\subsection{A joining on an entropy budget}

\begin{prop}\label{prop:rate}
Let $A$ have law \eqref{eq:source} and let $R$ be an ergodic
automorphism of entropy $t$ on a standard probability space.
The supremum of $\E(A_0 B_0)$ over joinings and real
observations $B_i=g\circ R^i$, $|g|\le1$, is $\cb(t)$.
If $0<t<\rho\log2$ there is no equality.
\end{prop}

\begin{proof}
For the upper bound, in any joining supply independent signs at
the zeros of $A$ to obtain $\xi$. Write $V^k=(V_0,\ldots,V_{k-1})$
for a block of any process $V$. The uniform law of a sign block
will be denoted by $U_k$. For finite $t$,
\begin{equation}\label{eq:information}
 \E D_{\rm KL}\big(\cL(\xi^k\mid M^k,B^k)\,\Vert\, U_k\big)
                                                     \le kt .
\end{equation}
Indeed, first quantize $B$ to a finite partition. The left
side is conditional mutual information. It is superadditive
in the block length since $\HH(\xi^k\mid M^k)=k\log 2$
and the entropy with both names given is subadditive. It
is at most the entropy of the quantized name. Apply this
to multiples of $k$ and use the entropy rate. Refine the
finite partitions and use martingale convergence of each
conditional sign probability to remove quantization.

Given the two conditioning names, replace $U_k$ by the product
law $Q$ with single-site densities
$\exp(s M_i B_i\xi_i)/\cosh(s M_i B_i)$ relative to fair signs,
where $s>0$. With $\alpha=\E(A_0B_0)$, the chain rule for
densities in \eqref{eq:information} gives
\begin{align}
 k(t-s\alpha+\rho\log\cosh s)
    &\ge \E D_{\rm KL}(\cL(\xi^k\mid M^k,B^k)\Vert Q)
             \notag\\
    &\quad+k\E M_0(\log\cosh s-\log\cosh(sB_0)).           \label{eq:kl}
\end{align}
Both terms are nonnegative. Minimizing
$(t+\rho\log\cosh s)/s$ gives \eqref{eq:cost} since
$I(\tanh s)=s\tanh s-\log\cosh s$. At infinite entropy just
use $|\alpha|\le\rho$.

At an interior rate the minimizing $s$ is positive and finite.
Equality would force $B_i=\pm1$ at each active site
($M_i=1$), and conditional law $Q$ for every $k$. Given
$M^k$, for every nonempty subset $E$ of the active sites,
\[
 0=\E\left(\prod_{i\in E}\xi_i\mid M^k\right)
      =(\tanh s)^{|E|}\E\left(\prod_{i\in E}B_i\mid M^k\right).
\]
Thus the active $B_i$ are conditionally independent fair signs.
Quantizing by the sign of $B_i$ (with either choice at zero)
gives block entropy at least $k\rho\log2$, a contradiction.

\subsect{Words with a uniform label}
For the reverse inequality take $0<r<t$ with $r$ finite.
The case $t=0$ is immediate. Choose $0<v<1$ with
$\rho I(v)<r$. For block length $H$ put
$d=\lfloor rH/\log2\rfloor$. Form a list of words indexed
by $b\in\mathbb F_2^d$, whose signs are
$(-1)^{(Gb)_i}$ for a random $H\times d$ matrix $G$
of independent fair bits. The words at two distinct nonzero
labels are independent and uniform, by linear independence
of the labels. For a fixed input with $m$ active sites, the
probability at any such label of score
$\sum_{i<H} A_i(-1)^{(Gb)_i}\ge mv$ is at least
$\exp(-m I(v)-O_v(\log(m+2)))$ by a single binomial term.
When $m/H$ is close to $\rho$ the expected number of successes
grows exponentially, and its variance is at most its mean.
By ergodicity of the mask the best score divided by $H$ is
therefore at least $\rho v-o(1)$ in expectation, with a
suitable deterministic choice of $G$.

Select a maximizing label, breaking ties uniformly. Given
any mask, its distribution is uniform over all $2^d$ labels.
Indeed multiplying the input signs by the word of a fixed
label preserves their law and translates the set of maximizers
by that label. This also works when there are repeated words.
It is the feature that lets us use the list in a prescribed
system.

\subsect{Reading labels from the second system}
Choose a finite alphabet law of entropy $r'$ with $r<r'<t$.
By \cite{Sinai,Seward}, $R$ has a factor consisting of
independent letters of this law and independent Bernoulli
markers of probability $\delta>0$ so small that the total
entropy is below $t$. Take $\delta H=o(1)$ as $H$ grows.
Between successive markers use complete blocks of $H$
sites from the left. The remaining sites have density at
most $\delta H$ in expectation, since each is within $H$
places before a marker.

From each block of letters extract a uniform label, allowing
failure of probability $o(1)$. Within each class with fixed
letter counts, divide the equiprobable words into groups of
$2^d$ and label each group bijectively. Declare failure on
the remainder. The number of classes is polynomial in $H$.
Words of probability $>\exp(-H(r+r')/2)$ have total mass
$o(1)$ by the law of large numbers. The remaining failures
have total mass at most a polynomial times
$2^d\exp(-H(r+r')/2)$.

To couple the processes, take the markers and the success
flags independently of the source, with their indicated
laws. On a successful block use the maximizing label, then
draw the letters conditionally on success and that label.
At failures and unused sites use the corresponding original
laws. Given the entire mask and the markers, the selected
labels on distinct successful blocks are independent and
uniform by the sign independence. Hence the letter and
marker marginal is the required product. The observation
reads the indicated sign of the word from the letters and
markers, and zero off successful blocks. The rule is
stationary and extends to $R$ by conditional sampling over
the factor. Averaging the offsets in a block gives correlation
at least $\rho v-o(1)$, since its start and success flag are
independent of the source. Let $v$ approach the allowed
endpoint and $r$ increase to $t$. This proves the proposition.
\end{proof}

\subsection{Passing to a continuous observation}

\begin{proof}[Proof of Theorem~\ref{th:main} apart from the alphabet]
For an aperiodic $T$ use the factors $\cA_i$ of entropies
$t_i$, $i=0,1$, and Theorem~\ref{th:alternate} below with
the three arithmetic points. For $F(z',y)=z'_0 f(y)$
the largest absolute value of a convergent average,
as we vary the single starting point for the entire average,
is the maximum of $|\int F|$ over the joinings transported from
$J_{\cA_0}(\nu,m)$. The upper limit allowing moving origins
is the corresponding maximum with $\cA_1$. Here $\nu$ is
the law of the arithmetic point in question. The same theorem
gives the asserted limit inferior and the common point $y_*$.

For either maximum write $\cA=\cA_i$, $t=t_i$. By
\eqref{eq:relative} we may project the observable on the
natural extension to $\cA$ by conditional expectation.
Proposition~\ref{prop:rate} gives the upper bound $\cb(t)$,
allowing a change of sign for the absolute value. For an
arbitrary model all joint limits are joinings, so using the
whole natural extension gives $\cb(h)$. This also handles
periodic systems with $h=t_0=t_1=0$, for which we can use
the finite cycle and any $y_*$.

For the lower bound take a joining with $\cA$ and an observable
$g$ on that factor giving correlation close to $\cb(t)$. To
use $g$ on the original system, for large $s$ approximate
$g\circ\Tt^s$ in $L^1(\hm)$ by a bounded observation at time
zero, still of modulus at most one. Indeed $g$ can be
approximated from time $-s$. Write $R$ for the invertible
map on the factor. Replace the factor coordinate $v$ in the
joining by $R^{-s}v$, which preserves invariance and both
marginals. The integral is preserved when the new test is
$g\circ R^s$, since $(g\circ R^s)(R^{-s}v)=g(v)$.
Take the conditionally independent extension of this new joining
and approximate the time-zero observation in $L^1(\kappa)$
by a member of $C_1(Y)$. The two errors bound the loss in
the integral. For $i=0$ Theorem~\ref{th:alternate} gives a
limit on one orbit with this value. For $i=1$ it gives the
value along a subsequence for $y_*$. This proves both
equalities of suprema. In both cases the signs can be
chosen to make the value nonnegative.

Ordinary convergence implies the same convergence on all the
harmonic windows by Abel summation. More precisely, if prefix
sums are bounded in modulus by $(c+\eta)N$ for $N\ge N_0$
and by $N$ otherwise, summation by parts on $(U,V]$ gives
an upper bound $(c+\eta)\log(V/U)+O(1+\log N_0)$ for the
modulus of the weighted sum, for $0\le c,\eta\le1$. The sum
of the weights differs from $\log(V/U)$ by $O(1)$. This also
transfers uniform upper bounds. If convergence is given,
apply the estimate after subtracting the limit and rescaling.

It remains to exclude equality for a fixed continuous $f$
when $t>0$. Either maximum would then give a joining
attaining the bound. Proposition~\ref{prop:rate} rules this out in the
interior. At saturation, changing the sign of $f$ if needed,
one would have $f(S^iy)=\xi_i$ on every active site almost
surely in the joining. Choose $1/2<r<\rho$, possible for all
three masks. For arbitrarily large $H$ there is positive
probability that the first $H$ sites include at least $rH$
active ones, all with positive signs. The same holds for all
negative signs. Thus the $H$-averages of $f$ take values at
least $2r-1$ and at most $1-2r$. This contradicts uniform
convergence in the uniquely ergodic system. The two joining descriptions apply
on harmonic windows as well.
\end{proof}

\section{How to impose an upper bound and insert orbits}\label{sec:plan}

We turn to Theorem~\ref{th:joining}. We will code $T$ by
one-sided arrays on a sequence of finite alphabets, without
assuming that $T$ is invertible. Work on its natural extension
when estimating probabilities. A decision at time $i$ will be
called \emph{available at $i$} if it is measurable in the
coordinate $\omega_i$. In particular anything available at
a later time is available at $i$. Almost sure statements about
the entire line are made on invariant sets of full measure.

\subsection{The inequality we will preserve}

Suppose for the moment that we have coded the system by an
array, with law $\kappa$ and model isomorphism $\Phi$. If
every limit $\gamma$ of \eqref{eq:shifted} satisfies
\begin{equation}\label{eq:target}
 \abs{\int A(z') f(y)\dd\gamma}
       \le C\norm{A}_\infty
            \norm{\E_{\hm}(f\circ\Phi\mid\cA)}_1
\end{equation}
for all continuous $A,f$ with an absolute constant $C$, we
will have proved \eqref{eq:relative}. Indeed we may shift
any two finite-window tests on the natural extensions
simultaneously into the future and apply \eqref{eq:target}.
The norm on the right stays the same by invariance of $\cA$.
Then use bounded approximation in $L^1$ on both marginals,
and apply the resulting inequality to the difference between
a function on the second extension and its conditional
expectation on $\cA$. A finite constant in
\eqref{eq:target} is therefore enough. We never need a
continuous realization of $\cA$.

At a finite stage the coding is a column $C(\omega_0)$
taking values in a finite alphabet of rows. Its name is
$C_i=C(\omega_i)$, $i\in\Z$. In this proof a test is a real
function of modulus at most one on a finite forward window
of columns. At the stage under consideration write $v_i^f$ for
$f(C_i,\ldots,C_{i+k-1})$ using a common width $k$, and put
\begin{equation}\label{eq:centres}
        m_f=\E v_0^f,\qquad u_f=\norm{\E(v_0^f\mid\cA)}_1 .
\end{equation}
The two numbers are calculated \emph{before} changing the
coding at this stage.

Use finitely many tests and finitely many weight sequences
$a_i=A(D^iz)$ with $A\in C_1(Z)$, and include the constant
one. At length $n$ use words of $n$ consecutive weights
starting at any $a_s$, $0\le s\le \exp(n^\beta)$, for an
exponent $0<\beta<1$ fixed during the stage. For an interval
$I$ of length $\ell\le n$ in a name, let $(w_i)_{i\in I}$
be any consecutive subword of any such word, in its given
order. At accuracy $\epsilon$ the desired two estimates for
the \emph{resulting} readings $v_i$ of test $f$ are
\begin{equation}\label{eq:D}
 \abs{\sum_{i\in I}v_i-m_f\ell}\le\epsilon n,\qquad
 \abs{\sum_{i\in I}w_i v_i}\le u_f\ell+\epsilon n.
\end{equation}
We require them at every $n$ above a threshold $P$. The first
will give unique ergodicity, the second \eqref{eq:target}.
When cutting $I$ we use \emph{the original $n$} on each
part. The weights may start too far along their sequence to
use the length of the part instead of $n$.

\subsection{Two tasks at each stage}

There will be an ordinary name, the measurable coding of $T$,
and special names on the half-line, one for each desired
orbit. We explain why two different lengths are needed.

\begin{enumerate}
\item The ordinary name can fail \eqref{eq:D} far along an
orbit, even if almost every orbit has good averages at its
origin. We will retain entire old tiles or replace long
intervals by better words. A replacement must work with any
of the prescribed weights. Even if it works perfectly in
isolation, repeating the same word at many different places
can cause large correlations. We will sample replacements
from the system itself and check collections of disjoint
proposals at once. A failed test at one length calls for a
proposal at a larger length.

\item A special name has a prescribed joint law with a point
$z$. Sample orbit pieces given a little information about
$z$. The distribution of some of these pieces can be very
different from a typical sample of the original system. The
purpose of \eqref{eq:relative} is to preserve a concentration
inequality even under this conditioning. We can then impose
\eqref{eq:D} on these names too.
\end{enumerate}

Use pieces of length $H$ for the sampling. On an already
constructed special name we want to retain a long prefix of
old rows, possibly much longer than $H$. We can choose that
prefix \emph{after} the sampling lengths and finite tests are
known. Only then do we choose $P$, large enough to make the
prefix negligible in \eqref{eq:D}. There are just finitely
many different $P$-words on the rows used so far. We can
insert each one needed for the special names with positive
probability in the ordinary coding, even for uncountably
many prescriptions. Later stages will preserve that positive
probability. This is how we put the special orbits in the
support.

\subsection{Junctions and the estimates below the new threshold}

A tiling of the integer line is specified by its junctions,
with half-open tiles $[a,b)$ between consecutive junctions.
The junctions in a measured name will be available at their
respective times. They need not be recognizable from the
letters. A \emph{true tile} is a word between consecutive
junctions occurring with positive probability at the stage in
question. A true segment is read from a name on a fixed set of
full measure carrying all the estimates from earlier stages.
We may and do require all tiles there to be true tiles.

After the stage with threshold $P$, the tiles have lengths
between $P$ and $2P$. At every subsequent change, on the old
rows each new tile is a concatenation of true old tiles. Suppose
the previous threshold was $q$. We will verify that the stage
with threshold $P$ preserves the preceding estimates up to
an absolute constant for $q\le n\le P$. Whatever we do at
still later stages, a segment of length at most $n\le P$
can then be read on at most two true tiles from the stage
with threshold $P$. Hence there is only one more cut to pay
for. This prevents a multiplication of errors over arbitrarily
many stages.

At the start of a stage we assume also that every interval
of some length $R\ge 2q$ contains junctions in all residue
classes modulo $q$. We have in reserve a word of length at
least $10R$ tiled by true tiles of length $q$. The reserve
satisfies the preceding \eqref{eq:D} at all $n\ge q$ on
subintervals, for readings wholly inside it. Whenever we
test a word taken from a longer name, we can charge at most
$2k$ for the last $k$ readings across its right edge. No
estimates are required of the last row just added. Tiles
carrying that row can be used in the reserve by taking
true occurrences. Initially $q=1$, every site is a junction,
and there are no estimates to preserve.

Here are two uses of the residue condition.
\begin{itemize}
\item Given a true segment of length $H\gg R$, take the
first junction in the residue class of the left endpoint
and the last junction in the class of the right endpoint,
inside the closed segment of endpoints. Copy the interior.
Replace the ends by suffixes of the reserve, each of length
at most $R$ divisible by $q$. This makes an exact concatenation
of true tiles. We call this operation repairing the ends.
A fixed segment selected in advance may be repaired in this way.
\item To write a proposed word of length $p$ to the left
of an old junction $r$ we can start writing at the right.
At $c=r-p$ go back in steps of $q$ to the first old junction
$l\le c$ so encountered. Put the suffix of the reserve on
$[l,c)$. To decide the letter at $i<c$ one does not have
to know $l$ if $l\le i$. It suffices to know whether there
was a meeting in $(i,c]$. If there was none, the distance
to $c$ specifies the letter. At $i$ itself one can check
whether there is a meeting. This second operation will be
used in the actual coding, where availability matters.
\end{itemize}

Sections~\ref{sec:words}--\ref{sec:sample} construct the
words and the names. Section~\ref{sec:assembly} carries
out the simultaneous insertion, including the construction of
the next reserve. Section~\ref{sec:weights} assembles the
stages and proves the asserted limits.

\section{Sampling words subject to interval tests}\label{sec:words}

Fix a stage. An auxiliary error $0<\tau<1/100$ will be chosen
small compared with the accuracy required at this stage. All
the estimates below denoted by $O(\tau)$ have absolute
constants. The lengths needed for them can depend on every
finite choice already made.

\subsection{An estimate that survives conditioning}

Use the old name and put
$\cG_i=\cA\vee\sigma(C_j:j\ge i)$. For $d\ge1$ write
\begin{equation}\label{eq:split}
 \psi_i^f=\E(v_i^f\mid\cA),\qquad
 Z_i^f=v_i^f-\E(v_i^f\mid\cG_{i+d}),\qquad
 R_i^f=v_i^f-\psi_i^f-Z_i^f .
\end{equation}
By reverse martingale convergence and \eqref{eq:tail},
$\sum_f\E|R_0^f|$ can be made arbitrarily small by taking
$d$ large. A crucial estimate for the remaining random part is
\begin{equation}\label{eq:mgf}
 \E\left(\exp\left(s\sum_{i\in I} b_iZ_i^f\right)
               \,\middle|\,\cA\right)
              \le \exp(2d s^2 |I|)\qquad (|b_i|\le1)
\end{equation}
for any deterministic coefficients on a finite interval and
any real $s$. Within each residue class modulo $d$ the
variables, read backwards, are martingale differences of
modulus at most two. Successive conditional expectations and
Hoeffding's bound \cite{Hoeff} give the estimate within a class
with $d=1$ in the exponent and its size in place of $|I|$.
Indeed for a mean zero variable in $[-2,2]$, the chord bound
for the exponential gives an exponential moment at most
$\cosh(2s)\le e^{2s^2}$, also conditionally.
Conditional H\"older with exponent $d$ then gives
\eqref{eq:mgf}. We can require the bound on a common set of
full measure by continuity in the coefficients. In particular
it holds under conditioning on the first coordinate of any
joining satisfying \eqref{eq:relative}, by integration with
respect to the conditional law of the factor.

To control the other two terms, declare a start $i$ bad for
length $b$ if for some test the averages of $\psi^f$ or
$|\psi^f|$ on $[i,i+b)$ differ from $m_f$ or $u_f$,
respectively, by more than $\tau$. Put
\[
        U_i=\sum_f |R_i^f|+\ind_{\{i\ {\rm bad\ for\ length}\ b\}}.
\]
Taking $d$ and $b$ large we can make $\E U_0$ as small as we
wish by ergodicity. This choice may depend on the accuracy
for the special names as well as on a budget for the measure
of changes.

Consider a collection of $r$ intervals taken from real names,
of total length $\ell\le n$. On their union the sum of
$\psi^f+R^f$ differs from $m_f\ell$ by at most
\begin{equation}\label{eq:predict}
                 O\left(\tau n+\sum U_i+br\right).
\end{equation}
The absolute value of a sum with arbitrary weights bounded
by one is at most $u_f\ell$ plus the same error. Indeed replace
$\psi^f$, respectively $|\psi^f|$, by its forward $b$-average
on each interval at cost $O(b)$ at the two ends. The bad
starts cost at most twice their count. This use of the
absolute value is why the simple norm in \eqref{eq:target}
is convenient.

Choose $s>0$ small enough that $2ds^2\le s\tau/100$.
At positive entropy fix a binary law with both probabilities
positive and entropy less than $h(T)$. If its largest mass is
$e^{-c_0}$ also require $4s<c_0/2$. We can round all weight
letters to within $\tau$ in a finite subset $F$ of $[-1,1]$
containing zero and one, at cost at most $2\tau n$ for sums
against the $Z_i^f$ on at most $n$ sites.

\subsection{A finite selection lemma}

The following argument has two uses. We will keep enough
choices of ordinary words to get an exponential moment bound,
and we will impose extra averages in the words used to realize
joinings. The independent blocks need not have the same law.

\begin{lem}\label{lem:avoid}
Let $H$ be sufficiently large. Take a finite string of
independent random blocks of lengths $H$ or $H+1$. Each
carries vectors $Z^f$ with entries of modulus at most two.
Suppose for a block of length $l$, every $f$ and every
$b'\in F^l$,
\begin{equation}\label{eq:block}
       \E\exp(s\langle b',Z^f\rangle)
                    \le 3\exp(s\tau l/100).
\end{equation}
Take $F$ symmetric. With positive probability, simultaneously
for every test, every $n\ge H$ and every segment of length
$\le n$ in the string,
\begin{equation}\label{eq:internal}
               \abs{\sum w_i Z_i^f}\le 10\tau n
\end{equation}
for every corresponding rounded subword of an allowed
$n$-word. One can include $n$ larger than the whole string.

There are two further conclusions.
\begin{enumerate}
 \item For a string of total length $p$, conditional on all
 the estimates \eqref{eq:internal}, for each $b'\in F^p$,
 \begin{equation}\label{eq:long}
          \E\exp(s\langle b',Z^f\rangle)\le e^{s\tau p}.
 \end{equation}
 \item Instead one can impose in addition the following
 conditions, still with positive probability. On each of
 a family of disjoint groups of $r_0$ consecutive blocks,
 the average of variables of modulus at most one, one read
 from each block, differs from its expectation by at most
 $\tau$. A fixed finite number of such averages is allowed
 per group, and $r_0$ can be taken arbitrarily large beyond
 a threshold.
\end{enumerate}
\end{lem}

\begin{proof}
Call a run of $r$ consecutive blocks forbidden if some segment
meeting exactly those blocks violates \eqref{eq:internal}.
Only $n\le r(H+1)/(5\tau)$ can matter. Also $n\ge H$ and
$r\le n/H+2$. Extend the weights by zeros to the ends of the
run. For fixed choices Markov's inequality and \eqref{eq:block}
bound the probability of a violation by
\[
                 2\cdot 3^r \exp(s\tau r(H+1)/100-10s\tau n).
\]
The logarithm of the number of choices of the two ends,
length parameter $n$, weight, offset and test is
$O_{\tau}(\log(rH)+(rH)^\beta)$, allowing dependence on the
finite lists. This is $o(rH)$ uniformly in $r$ as $H\to\infty$.
Thus a specified run has probability at most $e^{-c s\tau rH}$
of being forbidden for an absolute $c>0$. For the optional
conditions, also forbid the designated groups on failure of
their averages. By Hoeffding's inequality the combined bound
for any particular run is then
\[
             a_r=e^{-c s\tau rH}
                    +\ind_{\{r=r_0\}}e^{-c'\tau^2 r_0}
\]
for sufficiently large $r_0$. All conditions defining a
forbidden run use only that run.

Let $q_j$ be the probability of no forbidden run among the
first $j$ blocks. Then $q_0=1$ and
\begin{equation}\label{eq:rec}
 q_j\ge q_{j-1}-\sum_{r=1}^j a_r q_{j-r}
              \ge (1-\xi)q_{j-1}
\end{equation}
provided $\sum_{r\ge1} a_r(1-\xi)^{1-r}\le\xi$ with
$0<\xi<1$. Indeed a violation first appearing at $j$ ends
there, and the prefix before the violating run is independent
of it. The second inequality follows by induction using
$q_{j-r}\le q_{j-1}(1-\xi)^{1-r}$. Choose $\xi$ small
compared with $c'\tau^2$ and then $H,r_0$ sufficiently large.
This proves the existence assertions without any assumption
of independence between overlapping tests.

With only \eqref{eq:internal} take $\xi=e^{-c s\tau H/2}$.
Conditioning on success costs a factor at most
$(1-\xi)^{-p/H}$. The unconditional moment in \eqref{eq:long}
is at most $3^{p/H}e^{s\tau p/100}$, which proves
\eqref{eq:long} for large $H$.
\end{proof}

\subsection{The ordinary words}

Take a real segment of length $l=H$ or $H+1$, keeping
its labels from \eqref{eq:split} and its $U_i$, conditioned on
\begin{equation}\label{eq:good}
                          \sum_{i<l} U_i\le \tau l .
\end{equation}
We can make the failure probability less than any prescribed
positive number by choosing $\E U_0$ small enough, independently
of $H$. Require success probability at least $1/2$.
Equation~\eqref{eq:mgf} then gives \eqref{eq:block} with
factor two. We use the moment \emph{before} conditioning,
divided by the probability of success.

Repair the ends as in Section~\ref{sec:plan}. The labels
always refer to the original segment. A concatenation of
these repaired words, selected as in Lemma~\ref{lem:avoid},
satisfies \eqref{eq:D} with $O(\tau)$ in place of $\epsilon$
for every $n\ge H$ on its subintervals, with the usual charge
at the last edge. In fact at most $n/H+2$ blocks meet the
interval. Apply \eqref{eq:predict}, \eqref{eq:good} and
\eqref{eq:internal}, and charge $O((R+b+k)(n/H+2))$ sites.
Take $H$ sufficiently large after $R,b,k,\tau$.

For $q\le n<H$, at most two blocks meet the interval.
Each consists of one true segment and at most two reserve
segments. This proves the preceding stage's estimates up to
an absolute factor, with the additional cost of its test width
per edge. For $n\ge H$ the old tests are among the new ones.
To compare their parameters \eqref{eq:centres}, note that a
change on a set of probability $\eta$ in the preceding stage
changes each number for a test of width $k'$ by at most
$2k'\eta$, by the union bound and contraction in $L^1$.
These observations also apply to the special words constructed
later, as soon as they have \eqref{eq:good} and
\eqref{eq:internal}.

\section{Producing replacements from the given system}\label{sec:selection}

A replacement word now has two properties. It satisfies
internal tests down to length $H$, and it is made of true
old tiles. A third property is needed. The contributions of
\emph{many} replacements in a window of length $n$ must be
small in total, with an error of order $\tau n$ rather than
$\tau n$ per replacement.

Take $P$ a sufficiently large multiple of $H$. Later we
may impose further lower bounds and divisibilities on $P$.
For
\begin{equation}\label{eq:lengths}
 p_j=P^{2^j},\qquad \alpha_j=\tau 2^{-j-1},\qquad j\ge0,
\end{equation}
we will propose a word of length $p_j$ at every integer
right endpoint $r$, for use on $[r-p_j,r)$. We do not know
in advance which ones will be retained. We will make the
proposals available at $r$ and test each length separately.

\subsection{A test on collections of proposals}

Fix $j$ and put $p=p_j$. Each proposal has labels $Z^f$.
At an integer $t$ look at the following choices.
\begin{itemize}
\item Take $n\ge p$, and any collection of disjoint proposed
intervals with right endpoints in $[t,t+3n]$.
\item Place an allowed rounded subword for $n$, of length
at most $n$, on an interval anywhere on the line. Extend by
zero outside it, denoting the result by $w$.
\end{itemize}
Let $L$ be the total length of the chosen intervals and
let $Z_i^f$ be the proposed labels there. Call $t$ bad at
level $j$ if for some such choice and test
\begin{equation}\label{eq:failure}
        \abs{\sum_{\text{chosen sites }i}w_i Z_i^f}
                              >3\tau L+\alpha_j n.
\end{equation}
Only placements meeting $[t-p,t+3n)$ need be considered.

\begin{lem}\label{lem:proposal}
The proposals can be made from the given endomorphism, with
each proposed word satisfying the internal conditions of
Section~\ref{sec:words} and made of repaired $H$-blocks,
so that the bad-start indicators are available at their
respective times and
\begin{equation}\label{eq:risk}
             \Prb(t\text{ is bad at level }j)\le p_j^{-20}.
\end{equation}
\end{lem}

\begin{proof}
If $h(T)=0$, condition \eqref{eq:tail} forces $\cA$ to be
the whole field. Indeed for any finite partition the present
letter is measurable in its strict future by zero entropy
rate, hence in every further future by iteration. Thus $Z^f=0$
and any one ordinary word at each length suffices. We assume
$h(T)>0$ for the rest of the proof.

\subsect{A finite table}
Consider the law on strings of $p/H$ ordinary blocks conditioned
on the internal tests of Lemma~\ref{lem:avoid}. A seed of $p$
independent letters of the binary law fixed after
\eqref{eq:predict} will index a deterministic table of such
strings. We want, for every $b'\in F^p$ and $f$, the moment
under a random seed to satisfy
\begin{equation}\label{eq:seed}
           \E\exp(s\langle b',Z^f\rangle)\le e^{2s\tau p}.
\end{equation}
Draw a table entry independently from the conditioned law
for every possible seed. The moment as a function of this
table is a weighted sum of independent variables in
$[0,e^{2sp}]$, of expectation at most $e^{s\tau p}$ by
\eqref{eq:long}. The weights are the seed probabilities and
their squared sum is at most $e^{-c_0p}$. Hoeffding's inequality
bounds the probability of exceeding that expectation by
one by
\[
                    \exp(-2\exp((c_0-4s)p)).
\]
Summing over at most $|F|^p$ directions for each test leaves
a table with \eqref{eq:seed} for all of them. We can require
all its entries to have the almost sure properties of the
sampled words.

\subsect{An ideal random seed}
Use a Bernoulli factor of the natural extension, available by
\cite{Sinai,Seward}, with the prescribed binary law. As ideal
seed at $r$ use its letters on $[r,r+p)$. Disjoint proposals
at this level use disjoint seeds. This step requires no
independence of the Bernoulli factor from $\cA$ or from the
old name.

For the ideal proposals first halve $\alpha_j$ in
\eqref{eq:failure}. At fixed choices, independence and
\eqref{eq:seed} give probability at most
$2\exp(-s\alpha_j n/2)$. There are at most $3n/p+1$ endpoints,
so by the binomial bound the number of possible collections
is at most $\exp(O(n\log p/p))$ for $n\ge p$. The logarithm
of the number of other choices is $O(n^\beta+\log(n+1))$.
As $P$ grows,
\[
       \sup_{j\ge0}\frac{\log p_j/p_j+p_j^{\beta-1}}{\alpha_j}
                                    \ra 0 .
\]
It follows that the sum of the probabilities over all choices
and $n\ge p$ is less than $p^{-21}$, simultaneously for
every $j$. For instance, after the counts it is bounded by
$\sum_{n\ge p}2\exp(-s\alpha_j n/4)$ and
$\alpha_j p/\log p$ tends uniformly to infinity.

\subsect{Removing the dependence on the past}
For this level only, approximate the finite-valued ideal
seed at time zero within error probability $\delta$ by a
function of $\omega_{-a}$ for some $a\ge0$. This is possible
since those fields increase to generate the natural extension.
At time $r$ use that function of $\omega_r$. It approximates
the ideal seed at $r+a$. The common delay $a$ leaves all
the independence estimates for this level unchanged.

Let $D_i$ be the indicator of a seed mismatch on the extension.
The maximal ergodic inequality gives
\[
 \Prb\left\{\exists n\ge p:
       \sum_{i=t}^{t+3n} D_i>\alpha_j n/(8p)\right\}
                            \le 32p\delta/\alpha_j .
\]
Outside this event, replacing the ideal seeds in any chosen
collection changes a sum by at most
$4p\cdot\alpha_j n/(8p)$. Take $\delta$ small enough after
$p$ to prove \eqref{eq:risk}. The test used for the actual
bad-start indicator refers only to actual table entries at
$r\ge t$. All their labels, including the ones originally
sampled using $\cA$, are fixed parts of a finite table. Thus
the indicator is available at $t$.
\end{proof}

\begin{lem}\label{lem:aggregate}
Consider disjoint proposals, at possibly different levels,
such that the right endpoint of each is not bad at its
own level. In any test in \eqref{eq:D} with $n\ge P$ their
combined labels contribute $O(\tau n)$ to the weighted sum
on their intersection with the test interval.
\end{lem}

\begin{proof}
For a level $p_j\le n$ use the test at the first right
endpoint of that level meeting the interval, meaning the
endpoint of the first intersecting proposal. The other right
endpoints there are within $n+p_j$ places. Sum the upper
bounds in \eqref{eq:failure}. The total length $L$ summed
over these levels is at most $3n$, counting at most two
overhangs, and $\sum_j\alpha_j=\tau$. At most two proposals
longer than $n$ meet the interval. Use \eqref{eq:internal}
on each with this same $n$. Undoing the rounding costs at
most $2\tau n$.
\end{proof}

\section{Changing the measured name}\label{sec:coding}

We now decide where, and at which level, to use the proposals.
Two elementary precautions are useful. We test the original
readings themselves, since the summands in \eqref{eq:split}
need not be available at the time of a decision. We also
test all possible ways of retaining intervals after making
long replacements.

\subsection{The exceptional sets}

For $j\ge0$ let $E_{j+1}$ be the union of
$[t-p_{j+1}+1,t]$ over bad starts $t$ at level $j$.
These random sets are stationary, membership at a site is
available there, and
\begin{equation}\label{eq:higher}
             \Prb(0\in E_{j+1})\le p_{j+1}p_j^{-20}=p_j^{-18}.
\end{equation}

To define $E_0$, test at time $t$ the \emph{original}
readings on $[t,t+\ell)$ with $0\le\ell\le n$, $n\ge P$.
Allow restriction to any union $M$ of at most $n/P+4$
intervals inside that interval. Check the two bounds
\begin{equation}\label{eq:stop}
 \abs{\sum_{i\in M} v_i^f-m_f|M|}\le C_1\tau n,\qquad
 \abs{\sum_{i\in M} w_i v_i^f}\le u_f |M|+C_1\tau n
\end{equation}
with the weights still in their original positions.
Here $C_1$ is a sufficiently large absolute constant.
On any failure include $[t-P+1,t]$ in $E_0$.
The numbers in \eqref{eq:centres} are fixed, so that
membership at a site is again available there.

\begin{lem}\label{lem:rare}
The probability of $0\in E_0$ can be made arbitrarily small
by choosing $\E U_0$ small compared with $\tau$ and then
$P$ large. The total probability of the sets $E_j$ enlarged
to the left by $p_j+R$ sites and by $4q+2$ additional sites
on both sides can also be made arbitrarily small.
\end{lem}

\begin{proof}
On the natural extension, \eqref{eq:predict} shows that a
failure in \eqref{eq:stop} implies either
$\sum_{i=t}^{t+n-1} U_i>\tau n$ or a sum against $Z^f$
exceeding $\tau n$ in modulus. Here $P$ is large compared
with $b/\tau$. In the first case, if $0\in[t-P+1,t]$,
the sum from zero over $n+t\le 2n$ sites is also $>\tau n$.
By the maximal ergodic inequality the probability of this
possibility is at most $2\E U_0/\tau$. In particular no
factor $P$ multiplies this bound.

For $Z^f$, at fixed choices apply \eqref{eq:mgf} to the
deterministic weights restricted to $M$. There are at most
$\exp(O(n\log P/P))$ choices of $M$ by counting their ends.
The remaining choices cost $\exp(O(n^\beta+\log(n+1)))$.
Taking $P$ sufficiently large, the probability for a fixed
$t$ summed over $n\ge P$ is $O(e^{-c s\tau P})$, with $s$
as in Section~\ref{sec:words}. We can now afford a factor
$P$ for the possible $t$.

Each component of $E_j$ has length at least $p_j$. Thus the
specified enlargement costs at most a factor four for large
$P$. For instance the probability of a left endpoint of a
component is at most $\Prb(0\in E_j)/p_j$, since the first
$p_j$ sites of all components are disjoint. Use the same
argument for right endpoints. The assertion follows from
\eqref{eq:higher} and the estimate for $E_0$.
\end{proof}

\subsection{A backwards rule with no initial state}

On reaching an old junction $r$ from the right, proceed as follows.
\begin{enumerate}
\item If $r$ belongs to no $E_j$, keep the preceding old
tile and continue at its left end.
\item Otherwise use the largest $j$ with $r\in E_j$.
Write the proposal of length $p_j$ ending at $r$, join it
to the left by a suffix of the reserve as in
Section~\ref{sec:plan}, and continue at the old junction
reached by this operation.
\end{enumerate}
There is a largest index almost surely whenever needed, by
\eqref{eq:higher} and countability of the sites. That proposal
has a good right endpoint at its own level, since a bad one
would be in $E_{j+1}$.

To justify the rule on the entire line, call an old junction
$r$ safe if for every $j$ there is no $E_j$ in
$[r,r+p_j+R+2q]$. This can be tested at $r$. By
Lemma~\ref{lem:rare} there are almost surely safe junctions
arbitrarily far to the right. Indeed a site outside all the
enlargements has an old junction within $2q$ to its right,
and this junction is safe. Apply ergodicity. No proposal
and its additional suffix starting the backwards procedure
farther to the right can jump across a safe junction.
A step keeping an old tile cannot jump across it either.
Consequently we may start at any safe junction to the right
of a requested site. Every farther start gives the same
answer at that site.

This rule gives letters and a tiling by true old tiles,
available at their respective sites. In a retained tile
the old letter and the old junction indicator are available.
More explicitly, while looking for the previous junction we
scan back only to the requested site. If there was no junction
strictly between it and the current right endpoint, we retain
its letter and its old junction indicator.
If the requested site is in a proposal the table provides
both. For the suffix on the left use the test for a meeting
described in Section~\ref{sec:plan}. In particular one never
has to decide at the right end of a retained tile what its
length was. These countable tests give measurable functions.
The rule commutes with translation of the input, and the
change probability is bounded by Lemma~\ref{lem:rare}.

\subsection{Estimates before inserting the special words}

Take a test interval of length $\le n$, $n\ge P$. The retained
old tiles form at most $n/P+3$ stretches, since intervening
proposals have length at least $P$. Charge at most $2q$ sites
for the first retained tile met by the interval, even when
only a suffix of it is read. Starting at its right endpoint,
if it is inside the interval, use
\eqref{eq:stop} for the remaining retained sites. That
endpoint lies outside $E_0$. There are $O(n/P+1)$ suffixes
of length at most $R$ and as many boundaries between retained
stretches and replacements. Pay for them and for the tests
crossing their edges. This costs $O((R+k+q)(n/P+1))$.

Inside the proposals the total number of $H$-blocks met
is $O(n/H+1)$. Use \eqref{eq:good} and \eqref{eq:predict}
on their original labels, charging the repaired ends, and
use Lemma~\ref{lem:aggregate} on all $Z^f$ together. We
obtain \eqref{eq:D} with accuracy $O(\tau)$ and with the
coefficient $u_f$ multiplied only by the length used. The
same reasoning covers the unweighted test, for which the
labels $Z^f$ are tested against one.

For $q\le n\le P$ there are at most two proposals meeting the
window, and a bounded number of suffixes and retained stretches.
Within a proposal use Section~\ref{sec:words}, distinguishing
$n<H$ and $n\ge H$. On retained stretches and suffixes use
the preceding estimates directly. All pieces are tested with
the same $n$ and the correct offsets. Thus the preceding
estimates survive up to an absolute factor on this range.

Finally the new tiling, still by old tiles, has junctions in
every residue class modulo $q$ in each interval of length
$10R$. To see this, each repaired $H$-block has a true
interior of length at least $H-2R$ and two ends of length
at most $R$. Between consecutive such interiors in the same
proposal at most $2R$ sites intervene. Between proposals
there is also at most one extra suffix of length $R$ and
a stretch of retained tiles. Any $R$ sites entirely in a true
interior or a retained stretch suffice. An interval containing
no such $R$ sites cannot traverse a true interior, and its
length is less than $10R$ by these bounds. This residue
property will let us insert the special words without
consulting the past.

\section{Sampling the prescribed orbits}\label{sec:sample}

We now construct the special names independently of the
decisions in Section~\ref{sec:coding}. They use the same
ordinary name from the \emph{start} of the stage. We first
work on a half-line starting at a time $B$ to be chosen.
We will later keep the preceding special name on $[0,B)$
on its old rows. The length $P$ in the preceding two sections
can be taken as large as necessary after $B$.

\subsection{Taking a piece from a longer window}

Fix $z$ in $(Z,D)$, an invariant probability $\nu$, and
$\theta\in\Jr(\nu,m)$. We work with the law of
$(Z',\widehat\omega)$ under the lift $\widehat\theta$, using
only the time-zero coordinate $Z'$ in the first system.
The products to be tested are
\[
            F(z',\widehat\omega)=A(z')v_0^f(\widehat\omega),
             \qquad A\in C_1(Z),
\]
for finitely many $A,f$. For the time being there is no
genericity requirement on $z$. The weight sequence in an
interval test in Section~\ref{sec:words} may come from a
completely different point.

Take a window length $L\ge2H$ and an averaging length $M$
divisible by $H$, with $H/L,L/M\le\tau$. Choose a finite
partition $\cB$ of $Z$ with $\nu$-null boundaries, such that
$A\circ D^t$ has oscillation at most $\tau$ in each atom for
all the tests and $0\le t<L$. Such partitions with arbitrarily
small diameter can be obtained from balls of null boundary
by compactness and continuity. Define an atom function
\begin{equation}\label{eq:atom}
 h^F(z')=\E_{\widehat\theta}\left(
     \frac1L\sum_{t=0}^{L-1}F(D^t Z',\Tt^t\widehat\omega)
                          \,\middle|\,Z'\in\cB(z')\right)
\end{equation}
with value zero on null atoms, writing $\cB(z')$ for the
atom containing $z'$. Its integral is $\int F\dd\widehat\theta$.

Divide $[B,\infty)$ into intervals of length $M$ and each
of these into pieces of length $H$. On one such interval $I$
use the following independent choices for its pieces, adapting
the averaging in \cite[Lemma~5.1]{Normal}. For the piece
$[a,a+H)$ choose $s'$ uniformly in $\{0,\ldots,L-H\}$ and
put $b'=a-s'$. If $[b',b'+L)\subset I$ and $\cB(D^{b'}z)$
has positive mass, sample $(Z',\widehat\omega)$ under
$\widehat\theta$ given $Z'\in\cB(D^{b'}z)$. Use the old
name and labels on the interval $[s',s'+H)$ of that
sample. If the window or atom test fails, or if this
sample fails \eqref{eq:good} on that piece, use an independent
ordinary $H$-block from Section~\ref{sec:words} instead.

The sampling rule has a useful uniform bound. Conditioning
on an atom of tiny mass can severely affect the distribution
of a name. But by \eqref{eq:relative} the law of the second
coordinate given that atom is a mixture of the original laws
conditional on $\cA$. The bound \eqref{eq:mgf} applies also
to translated coefficients, and survives this conditioning
with no loss. Keeping only successes can only decrease the
unnormalized exponential moment. The independent substitute
has moment at most twice the original upper bound. This
gives \eqref{eq:block} with factor three for every piece.

\subsection{The error from substituted pieces}

For a given window start, the grid pieces in the window
begin at offsets in a single residue class modulo $H$.
We need an estimate that holds for every such class.
On a positive-mass atom put
\begin{equation}\label{eq:realfailure}
          e(z')=\E_{\widehat\theta}\left(
             \frac{1}{\tau L}\sum_{i=0}^{L-1}U_i
                     \,\middle|\,Z'\in\cB(z')\right)\wedge 1,
\end{equation}
and set $e=1$ on null atoms. Thus
$\int e\dd\nu\le\E U_0/\tau$.
For each piece let $X_i^f$,
$i$ in the piece, be the readings on the sampled or
substituted original name, evaluated there before repairing
ends. For $z_i=D^iz$ we have
\begin{equation}\label{eq:average}
 \abs{\frac1M\sum_{i\in I}
       \big(A(z_i)\E X_i^f-h^F(z_i)\big)}
          \le C\tau+\frac{C}{M}\sum_{i\in I} e(z_i).
\end{equation}

To verify this, first ignore substitutions on rejected
positive-mass samples. Group the expected sum by the start
$b'$ of the sampled window. A complete window receives all
grid pieces contained in it, with coefficient
$1/(M(L-H+1))$ per site. Replace $A(z_{b'+t})$ by
$A(D^t Z')$ on each such piece at cost at most $\tau$
in the mean. Filling the omitted ends of total length less
than $2H$ and using coefficient $1/(ML)$ costs $O(H/L)$
after summation over starts. The pieces affected by incomplete
windows and the missing starts at the right end cost
$O(L/M)$. Each null start costs $O(1/M)$. These are the
estimates for the window sampling.

To bound the cost of rejections, use the conditional expectation
of the sum of $U_i$ on a piece divided by $\tau H$ as an
upper bound for the probability of rejecting it.
The pieces for that start are disjoint. Multiplying by
$2H/(M(L-H+1))$ and summing gives the bound $4e(z_{b'})/M$,
using also the trivial bound when the expectation is large.
This proves \eqref{eq:average} with \eqref{eq:realfailure}.

\subsection{A simultaneous choice for the half-line}

Apply Lemma~\ref{lem:avoid} with its extra averages on
groups of $M/H$ blocks. Use the variables
$H^{-1}\sum A(z_i)X_i^f$ on each piece, and take $M/H$
large enough for all tests. In each chosen realization
repair all ends as in Section~\ref{sec:plan}. Every piece
satisfies \eqref{eq:good} and the string has the internal
control \eqref{eq:internal}. Thus the repaired readings
$v_i^{f,\mathrm{sp}}$ satisfy \eqref{eq:D} at accuracy
$O(\tau)$ for $n\ge H$, and the old estimates up to an
absolute factor on $q\le n\le H$. Moreover, on each complete
interval $I$ of length $M$ in the division,
\begin{equation}\label{eq:local}
 \abs{\frac1M\sum_{i\in I}
       \big(A(z_i)v_i^{f,\mathrm{sp}}-h^F(z_i)\big)}
       \le C\tau+\frac{C}{M}\sum_{i\in I}e(z_i).
\end{equation}
Repairing the ends and evaluating the tests on the resulting
name costs $O((R+k)/H)$. All these conclusions on letters
and junctions can first be imposed on arbitrarily long
finite strings, with the usual edge charge, and then on the
half-line by compactness of the finite alphabets. We need
neither conditioning on an infinite intersection nor a
selection measurable in $\theta$.

In particular all numerical choices are independent of
$\theta$. The functions in \eqref{eq:atom} and
\eqref{eq:realfailure} may depend on it, but they are
constant on the chosen atoms and the integral bound is
uniform. In Section~\ref{sec:weights} we use just these facts
and \eqref{eq:local} to pass from intervals to the desired
weights.

\section{Putting the prescribed words in the support}\label{sec:assembly}

At this point we know how to obtain the measured name of
Section~\ref{sec:coding} and the half-lines of
Section~\ref{sec:sample}. We complete a stage by arranging
that every bounded piece required by those half-lines occurs
in the measured name. In doing so we must prepare the
residue condition and the reserve for the next stage.

\subsection{The common prefix length}

Between stages we append one raw row, as described below.
Every special name already under construction has a tiling
from zero by true tiles of length $q$ on the rows preceding
this raw row. Take a common cut $B$ divisible by $q$.
On $[0,B)$ retain those rows. Complete each tile on the
raw row by any positive probability occurrence with its
specified junctions. There is such a completion since the
row has a finite alphabet and was appended without changing
the tiling. On $[B,\infty)$
take the name of Section~\ref{sec:sample}. For a prescription
first treated at this stage, copy the old prefix of any
existing special name. One can maintain such a name from
the outset by including a one-point system in part
\ref{it:generic}. Initially there are no preceding estimates
and the prefix can be tiled by single letters of positive
probability in the first raw row.

Take $P$ divisible by both $H$ and $q$, with $B$ divisible
by $H$ too. We can and do take $B/P\le\tau$, no matter
how large a cut was needed in the sampling. The new special
name is tiled from zero by words of length $P$, each an exact
concatenation of true old tiles on the old rows, including
the word containing the cut. Moreover it satisfies
\eqref{eq:D} with accuracy $O(\tau)$ for $n\ge P$ by
charging the entire prefix. For $q\le n\le P$ it preserves
the preceding estimates up to an absolute factor. Split
at $B$, apply the preceding special estimates on the left
and the bounds of Section~\ref{sec:sample} on the right.
If $n\ge H$ on the latter part use also the comparison of
the centres at the end of Section~\ref{sec:words}.

Let $\cW$ consist of the $P$-words in the indicated tilings
of \emph{all} these special names. It is a finite set. The
number of prescriptions, and the number of occurrences of a
word in those prescriptions, play no role in what follows.

\subsection{The chain to insert}

For each $W\in\cW$ form the chain of words
\[
 \underbrace{W}_{P}
 \quad
 \underbrace{U_1\ \cdots\ U_P}_{P\ \text{words of length }P}
 \quad
 \underbrace{V_1\ \cdots\ V_P}_{P\ \text{words of length }P+1}
 \quad
 \underbrace{U_*}_{P}.
\]
Its length is $D_0=2P^2+3P$. The part after $W$ is common
to every chain. Construct this whole part at once by
Lemma~\ref{lem:avoid} with ordinary blocks. Use $P/H$ blocks
per word, with one of length $H+1$ in each $V_i$. Repair
their ends. Thus the common part has the estimates of
Section~\ref{sec:words} on every segment. We have not paid
one error for each $U_i$ or each $V_i$. The word $W$ adds
just one cut, by the preceding subsection.

Fix a large integer $C_2$, and let $G=C_2D_0$. We shall insert
chains ending at junctions of the provisional tiling in
Section~\ref{sec:coding}, with successive ends at distances
between $G$ and $4(G+2q)+2q$. The following elementary rule
ensures availability for endomorphisms.

\begin{lem}\label{lem:markers}
Given available junctions with gaps $\le b$, one can choose
available marked junctions with gaps between $G$ and
$4(G+b)+b$ on a set of full measure.
\end{lem}

\begin{proof}
Put $J=G+b$. Choose a positive measure set with no return
in the first $4J$ steps. Indeed almost every orbit has
distinct first $4J+1$ states by aperiodicity. In a refining
sequence of finite partitions separating points, a name
with all those letters distinct must have positive probability
for some partition. Use its cylinder. Visits occur infinitely
often in both directions on the natural extension.

Place preliminary marks at sites whose distance to the next
visit, counting a present visit as distance zero, is a
strictly positive multiple of $2J$. The gaps are $2J$
inside a visit interval and between $2J+1$ and $4J$ across
a visit. Move each mark back to the last junction at or
before it. The shift is at most $b$. At a junction it
suffices to test for a preliminary mark before the next
junction, including the present site. This proves both
availability and the asserted gaps.
\end{proof}

Partition the positive measure set of marked ends into
$|\cW|$ measurable sets of positive measure and assign a
different $W$ to each. Work on the original space, which
is nonatomic by aperiodicity and ergodicity. At each marked
end $e$ write its chain on $[e-D_0,e)$. Connect on the
left to the provisional tiling by the suffix construction
of Section~\ref{sec:plan}, now of length at most $10R$.
The provisional junctions, including those inside
replacements, have the required residues within that distance.
From now on use these junctions outside the insertion and
the recorded tilings by true old tiles inside it. The original
junctions used to decide the replacements have served their
purpose. For $P$ large these modifications are disjoint.
They are available at the sites being changed, since the
marked end, the choice of chain and the junction tests are
all read towards the right. They cost at most
$(D_0+10R)/G$ in probability by separation and invariance.

For $P\le n<G$ an interval meets at most two inserted
chains with their suffixes. Split there, charging the extra
suffixes in full for this range of $n$, and use the existing
estimates with the same $n$ on the at most three outside
intervals. For $n\ge G$ compare with the entire provisional
name. The error after division by $n$ is
$O((D_0+10R+k)/G)$. For $q\le n\le P$ use the preceding
estimates on each part, including the reserve suffixes.
This last step is why a long repetition of an arbitrary
tile of length $q$ would not suffice.

\subsection{The new tiling}

In each chain mark as new junctions the beginning and
all internal word boundaries. Do not prescribe its right
endpoint. The final word $U_*$ allows the following
backwards grouping without knowing the distance to the
preceding chain.

Between a chain end $e$ and the beginning $d$ of the next
chain, start at $d$ and successively take the first junction
of the modified old tiling at distance at least $P$ going
backwards, as long as it lies in $[e,d)$. If $e$ itself
is selected, stop there. If it is not, the gap remaining at
$e$ is less than $P$, since $e$ is an old junction. Attach
the gap to $U_*$. Thus grouped lengths are in $[P,P+2q]$
or in $[P,2P)$, and every new tile is made of true old
tiles. A site in a chain is recognized from its end.
At a site outside the chains, run the grouping from the
next chain beginning just as far back as that site.
It is a new junction exactly when selected by this scan.
This also handles a site equal to a chain end. All
information used is available there. In particular it is
unnecessary to locate $e$ to the left of the site.

The consecutive boundaries at spacing $P+1$ meet every
residue class modulo $P$. By the gap bound for the ends,
every interval of length $R'=10G$ contains such a complete
set. Each word of $\cW$ and each $U_i$ is a true new tile
since its occurrence has positive probability.

For the next reserve take $K=500C_2+5$ copies of
$U_1\cdots U_P$. Their length exceeds $10R'$. Each copy
satisfies the new estimates at accuracy $O(\tau)$ for
$n\ge P$, including lengths $n$ larger than the copy.
For a segment of the reserve add these errors at most $K$
times and pay $O(Kk)$ at the edges. The terms involving
$m_f$ and $u_f$ use the actual lengths and thus add without
a factor $K$. We use this finite reserve only. The next
row, when needed, is put on the tiles of the reserve by
taking actual occurrences, without changing any of the
present readings.

\subsection{Order of choices and induction}

We make explicit the available choices. The stage number will
now be denoted by $l\ge1$. Take nonincreasing accuracies
$\epsilon_l\downarrow0$, for instance $2^{-l}$. Fix the
finite lists of tests, weights and the data treated at this
stage. The width $k_l$ of the tests can be required to be
at most $l$, by introducing them sufficiently slowly. Take
a change budget
\[
            \eta_l\le \min(4^{-l},\epsilon_l/(10k_l))
\]
subject also to the support requirements below.
\begin{enumerate}
\item Choose $C_2$ so large that the measure and long-interval
errors from chain insertion are respectively less than
$\eta_l/2$ and $\epsilon_l/4$ for large $P$. This fixes $K$.
\item Choose $\tau=\tau_l$ sufficiently small compared with
$\epsilon_l/K$ and summable in $l$. Choose $d,b$ for
\eqref{eq:split} and \eqref{eq:predict} so that
$\E U_0/\tau$ is small enough for Lemma~\ref{lem:rare}
with measure budget $\eta_l/2$, and at most $2^{-l-2}$.
Fix $s$ and the rounding.
\item Choose $H$ large, in particular making all the
$O((R+b+k_l)/H)$ errors small compared with $\tau$.
Take the longer sampling lengths $L,M$ and the finite
partitions, common lengths for the finitely many entries
at this stage. Make $H,L,M$ strictly increasing from one
stage to the next. Include in the finite lists, before
choosing $H$, the products required on this visit to the
target for part~\ref{it:many} of Theorem~\ref{th:joining}. Choose the prefix cut $B=B_l$, a multiple
of $q,H,M$ and all earlier lengths $M_i$,
regardless of changes in the list of targets. Its additional
lower bounds are given in Section~\ref{sec:weights}.
\item Finally take $P=P_l$ sufficiently large, divisible by
$H,M,q$, with $k_l/P_l\le\epsilon_l$, $P_l>2q$, and
$B_l/P_l\le\tau$. This fixes the new tiling lengths.
Use the accuracy margins above, decreasing $\tau_l$ at its
choice and enlarging $P_l$ if needed, to obtain
\eqref{eq:D} at accuracy $\epsilon_l$ on the ordinary name,
the reserve and the special names, for $n\ge P_l$.
\end{enumerate}
Add one fresh row, the next of a fixed sequence of finite
partitions increasing to generate the original space.
These raw rows are never required to meet tests before
the subsequent stage. Start the whole construction with
the first such row.

For later use, on the range $P_{l-1}\le n\le P_l$ the
estimates with the previous centres have errors at most
$C\epsilon_{l-1}n$ and, if necessary, the coefficient of
$u_f$ is bounded by an absolute constant. Indeed every
splitting used on this range has a bounded number of parts.
The charge for crossing tests is $O(k_{l-1})$ and the
comparison of centres costs at most
$2k_{l-1}\eta_{l-1}n$. The possibly large $K$ has already
been paid for in making the preceding reserve. Each use
of a reserve is a single segment at this check.

To retain positive measure on special words, record after
stage $l$ the minimum $a_l>0$ of the probabilities of reading
the members of $\cW$ at the origin on these rows. Require
\begin{equation}\label{eq:support}
                       \sum_{i>l}\eta_i<a_l/(2P_l).
\end{equation}
One can impose this by bounding each later budget by a
corresponding term of a geometric series, using only finitely
many restrictions at each step. Invariance and a union bound
then ensure the word probabilities remain positive in the
limit. We use full occurrences of the words here, without
any requirement that the junction indicators themselves
stabilize.

\section{The limiting model and the prescribed averages}\label{sec:weights}

We finish the proof of Theorem~\ref{th:joining}. In particular
we explain why a single choice of cut times suffices for
all the joinings in part \ref{it:generic}. We start by
describing the model for any sequence of cuts satisfying the
previous section, then specify the further lower bounds on
those cuts.

\subsection{The measured coding and the uniform restriction}

By summability of the change probabilities, the columns
converge almost surely on each fixed set of rows. More
precisely at time zero only finitely many stages make any
change on their existing rows. Consequently the row introduced
by each sufficiently late stage is correct at time zero,
almost surely. The refining partitions recover the original
point modulo null sets. The one-sided name defines a measured
isomorphism $\Phi$ onto its law $\kappa$, with $S$ the
left shift. Here we use the availability of all the decisions
at their respective times. Put $Y=\operatorname{supp}\kappa$
in the compact product of the arrays.

The tests used in \eqref{eq:D} exhaust, in increasing
finite lists, the rational-valued functions of finitely many
rows and forward sites with norm at most one. They are dense
in $C_1(Y)$ after restriction. The weights exhaust dense
lists of real continuous tests of norm at most one in the
first systems of part \ref{it:upper}, and we take the
exponents $\beta$ increasing to one. Fix one test and one
weight. For $P_l\le n\le P_{l+1}$, the estimate for stage
$l+1$ on the previous range, with centres from the start
of stage $l$, applies with a further absolute factor at all
later stages. Indeed on these rows a segment of length
$\le n$ uses at most two true tiles of stage $l+1$.
Up to at most two right edges one may evaluate the tests
on their original names. For fixed $n$ and a fixed segment
the resulting bounds pass to $\kappa$ almost surely and
then to the support by closedness. The same applies to all
the finitely many offsets allowed at this length.

The centres $m_f,u_f$ at the start of the stages tend to
$\int f\dd\kappa$ and
$\|\E_{\hm}(f\circ\Phi\mid\cA)\|_1$ by bounded convergence
and contraction. Thus ordinary unweighted averages converge
uniformly to $\int f\dd\kappa$. This gives unique ergodicity.
Since the law has full support, a proper nonempty closed
forward invariant subset would carry another invariant
probability. The system is minimal.

The weighted estimate gives \eqref{eq:target} on the dense
lists, and then for all continuous tests by homogeneity and
uniform approximation. The same bound holds on harmonic
windows without the shift of the first origin, by the
uniform Abel estimate of Section~\ref{sec:arith}. The
marginals of any limits on the second system are $\kappa$
since the weights are asymptotically invariant. The argument
after \eqref{eq:target} proves part \ref{it:upper}.

\subsection{The special names in the support}

Each special name stabilizes on every fixed rectangle, by
retention of the prefix on the older rows and $B_l\to\infty$.
The limit belongs to $Y$. Indeed each prefix on a finite
number of rows is contained, after stabilization, in a
special word starting at zero at a sufficiently high stage.
The word has positive probability in the limit by
\eqref{eq:support}. For an entry being treated at stage $l$, on
$[B_l,B_{l+1})$ the limiting readings on the rows present
at the start of that stage are exactly those written by its
special sampling. The raw row appended afterwards is filled
in at the next stage. A test extending beyond the end
of this interval can be charged to the last few sites there.

\subsection{Placing the cuts for all prescribed weights}

We may truncate and renormalize the weights to have finite
support with error tending to zero in $\ell^1$. This preserves
\eqref{eq:reiter} and all limiting assertions. Number the
entries of part \ref{it:generic}, treating the first $l$ at
stage $l$, with harmless repetitions for a finite list.
Choose an increasing finite list of products
$A(z')f(y)$ for each entry, dense by linear combinations.
Use the rational cylinder tests described above for $f$
and a dense sequence in $C_1(Z)$ for $A$. The products used
at any stage respect the available rows and width. We
suppress the entry index.

At stage $l$ use $L_l,M_l,\cB_l$ for the length and
partition choices in Section~\ref{sec:sample}, requiring
$M_l$ increasing and the partitions refining with diameters
tending to zero. For a family of points this partition uses
only the common law and tests. Before choosing $B_l$ take
strictly increasing indices $n_l$ with the property that for
all $j\ge n_l$, for all entries treated so far,
\begin{equation}\label{eq:thresholds}
 M_l\delta(w_j)\le 1/l,\qquad
 \sum_{C\in\cB_l}\abs{\sum_{i:D^iz\in C} w_j(i)-\nu(C)}
                                               \le 1/l .
\end{equation}
Genericity gives the latter condition, uniformly in the
prescribed family by bounding each indicator above and
below by continuous functions with arbitrarily small
integral difference. Take $B_l$ beyond all the supports
with $j<n_l$ in these entries. Choose it strictly increasing
and divisible as in Section~\ref{sec:assembly}. In particular
$[B_l,B_{l+1})$ is a union of whole $M_l$-intervals.

When $n_l\le j<n_{l+1}$ all positive weights are before
$B_{l+1}$. Replacing $w_j$ by its average on each of the
successive stage intervals of lengths $M_i$, $i\le l$,
costs at most $M_l\delta(w_j)$ in $\ell^1$. Indeed on
each interval the sum of deviations from its mean is
bounded by its length times the sum of absolute internal
increments. Sites before the first relevant cut can be
left unchanged. Each fixed prefix has negligible weight as
$j\to\infty$ since $\sup_i w_j(i)\le\delta(w_j)$. The
cost of any fixed number of sites per averaging interval
tends to zero as well, by this flattening and $M_i\to\infty$.
Thus the edge charges for tests on the special names vanish.

\subsection{Changing the sampling length}

Fix a joining $\theta$ and one of the test products. The product on the final
arrays is fixed, but its reading before stage $l$ gives a
function $F_l$ in Section~\ref{sec:sample} that can change
from stage to stage. Its limit on the
measured space is $F(z',\widehat\omega)=A(z')f(\Phi(\omega_0))$.
We have
\[
                  \sum_l\norm{F_l-F}_{L^1(\widehat\theta)}
                                                    <\infty ,
\]
omitting the finite initial stages before the test was
introduced. Indeed a test of fixed width $k$ has difference
bounded in mean by $2k\sum_{i\ge l}\eta_i$.
By Birkhoff's theorem the averages of $F$ at lengths $L_l$
converge almost surely. By invariance and this summability
the same holds with $F_l$ in place of $F$. Call the latter
averages $V_l$ and their common limit $V$.

Let $h_l$ and $e_l$ be the atom functions in \eqref{eq:atom}
and \eqref{eq:realfailure} at stage $l$. The conditional
averaging argument of \cite[Lemma~5.2]{Normal} gives
\begin{equation}\label{eq:envelope}
           \int\sup_{i\ge r}|h_i-h_r|\dd\nu\ra0
                            \qquad (r\to\infty).
\end{equation}
For completeness pull the partitions back from the first
coordinate. For $i\ge r$,
\[
 |h_i-\E(V\mid\cB_i)|
       \le \E\big(\sup_{s\ge r}|V_s-V|\mid\cB_i\big)
                  \quad\text{almost surely}.
\]
For each $r$, the right side converges as $i$ increases
by martingale convergence. These limits decrease to zero
as $r\to\infty$ by conditional bounded convergence. The
conditional expectations of $V$ converge as well, proving
almost sure convergence of $h_i$ and hence \eqref{eq:envelope}.
No ergodicity is required of this joining.

For $n_l\le j<n_{l+1}$, after flattening the weights apply
\eqref{eq:local} on each averaging interval and restore
the weights. On stages $r$ to $l$, replacing the current
$h_i$ by $h_r$ and paying the rejections costs at most
the weighted average of
\[
             \max_{r\le i\le l}|h_i-h_r|
                       + C\max_{r\le i\le l} e_i ,
\]
besides $o(1)$ and $O(\sup_{i\ge r}\tau_i)$. This function
is constant on the atoms of $\cB_l$ and bounded by $2+C$.
By \eqref{eq:thresholds} its weighted average is at most
its integral plus $(2+C)/l$. The first term in the integral
is small by \eqref{eq:envelope}, and the second is bounded
by $C\sum_{i\ge r} 2^{-i-2}$. Earlier stages have vanishing
mass for fixed $r$. Finally the weighted average of $h_r$
tends to its integral, which is $\int F_r\dd\widehat\theta$.
Let $j$ and then $r$ tend to infinity. This proves
\eqref{eq:whole} on all products and hence proves part
\ref{it:generic}.

\subsection{A single orbit for many subsequences}

For each entry of part \ref{it:many} choose a countable
dense set of target joinings in the indicated union before
transport by $\Phi$. Here one can realize the original
standard probability space modulo null sets as a Borel
subset of a compact metric space and use weak convergence of
the laws there. All second marginals are fixed. Consequently
these choices remain dense after transport to the final
model. In fact for a continuous test on the final model,
approximate its pullback in $L^1(m)$ by continuous tests on
the auxiliary compact space. The approximation error on
each product test with a bounded first factor is uniform in
the joining. The same argument works with varying first
marginals. Separability follows from second countability
of the ambient probability space in its weak topology.

Enumerate all these targets so that each returns infinitely
often. Maintain one more special name. At stage $l$ use
the scheduled target and its entry in
Section~\ref{sec:sample}, treating an increasing number of
products along its visits. No refinement relative to previous
targets is needed. Include the required numerical lower bounds
for $H,L_l,M_l$ at that stage. After choosing $B_l$ select
a sufficiently late $w_j$ on a subsequence giving the target
first marginal. Require $j$ larger than previous choices,
the mass before $B_l$ at most $1/l$, and both estimates in
\eqref{eq:thresholds} for this one weight and the partition
of this target. Require $B_{l+1}$ to be beyond its support.

Flatten on the new intervals, use \eqref{eq:local}, and
compare the two atom functions directly with their integrals
using \eqref{eq:thresholds}. This gives error tending to
zero, including the change from the present coding to the
limit in the integral. We thus realize each target along a
subsequence for the one special name. The set of subsequential
limits is closed, proving \eqref{eq:many}. This completes
the proof of Theorem~\ref{th:joining}.

\section{Separating limits from subsequential limits}\label{sec:alternate}

We now change just one feature of the construction. At
alternate stages we use a smaller factor. Let
$\cA_0\subset\cA_1$ both satisfy \eqref{eq:tail}. They can
be chosen with entropies $0\le t_0\le t_1\le h(T)$.
Indeed choose $\cA_1$ by Lemma~\ref{lem:choose} and then
$\cA_0$ by the same construction inside $\cA_1$. To see
that the tail condition for $\cA_0$ holds in the whole
system, any partition $\beta'$ in such a tail has
$h(\beta'\mid\cA_0)=0$ by the proof of that lemma when
$t_0$ is finite. Its conditional rate over $\cA_1$ is then
also zero. By maximality at $t_1$, or because $\cA_1$
is the whole system, $\beta'$ is measurable in $\cA_1$.
Maximality inside $\cA_1$ finishes the argument. At equal
rates take the same factor twice.

Suppose $z$ is generic for $\nu$. For a model isomorphism
$\Phi$ denote by
\[
              K_i(z)=\Phi_* J_{\cA_i}(\nu,m)\qquad(i=0,1)
\]
the two sets of joinings on the compact models. Then
$K_0(z)\subset K_1(z)$ by iterated conditioning. Both sets
are compact and convex. For closedness, natural extension
is continuous on invariant laws on compact systems, by the
earliest-coordinate description of finite windows.
The conditional equalities \eqref{eq:relative} are closed
when tested with continuous functions, since the conditional
expectation on the right can be approximated in $L^1$ of
the fixed second marginal by continuous functions. The
equalities extend to bounded measurable functions by
approximation. Here the factors are transported to the
natural extension of the chosen model.

For $F\in C(Z\times Y,\R)$ put
\[
       b_N(F,y)=\frac1N\sum_{i<N,\ i\ge0} F(D^iz,S^iy),
       \qquad M_N(F)=\max_{y\in Y} b_N(F,y).
\]

\begin{thm}\label{th:alternate}
For any countable list of generic points, in the setting of
Theorem~\ref{th:joining}, one can choose one strictly ergodic
model and one $y_*$ with the following properties for every
listed $z$.
\begin{enumerate}
\item The joint laws obtainable as full prefix limits, by
choosing $y$ after the law, are exactly $K_0(z)$.
The joint subsequential limits at $y_*$ are exactly $K_1(z)$,
even if one allows varying origins for the upper inclusion.
\item The set of limits of $b_N(F,y)$ on fixed orbits for
which it converges is precisely the interval of integrals
over $K_0(z)$. Also
\begin{align}
 \liminf_N M_N(F)&=\max_{\theta\in K_0(z)}\int F\dd\theta,
                                                     \label{eq:low}\\
 \limsup_N M_N(F)&=\max_{\theta\in K_1(z)}\int F\dd\theta
                          =\limsup_N b_N(F,y_*).     \label{eq:high}
\end{align}
Define $M_N^{\rm abs}(F)=\max_{y\in Y}|b_N(F,y)|$.
Its limit inferior and limit superior are given by the same
two formulas with $|\int F\dd\theta|$ in the maxima. The
limit superior also equals $\limsup_N|b_N(F,y_*)|$.
\end{enumerate}
These assertions hold simultaneously for averages on
harmonic windows as in Theorem~\ref{th:main}, and for
logarithmic prefixes with weights proportional to $1/n$
at $i=n-1$, $1\le n\le N$.
\end{thm}

\begin{proof}
Use $\cA_0$ in odd stages and $\cA_1$ in even stages.
Take the sampling lengths in each new stage so large that
\begin{equation}\label{eq:longgap}
                   H_{l+1}>(2P_l)^{l+1}.
\end{equation}
There is no upper bound on these lengths. We check the
two places where the choice of factor matters.

\subsect{Which joinings can be sampled}
Use the special names for full limits only for joinings
over $\cA_0$ in the sense of \eqref{eq:relative}. These
joinings also satisfy \eqref{eq:relative} over $\cA_1$.
Hence the conditional moment bound required in
Section~\ref{sec:sample} holds at every stage. The atom
averages \eqref{eq:atom} for a fixed target always use
that same joining. The bounds on rejections are summable
whichever factor was used to define $U$. No other part of
the proof of full convergence depends on using the same
factor each time. Consequently every member of $K_0(z)$
occurs along all prefixes and hence on all the stated
harmonic windows.

For the one additional name in \eqref{eq:many}, schedule
all the targets for $\cA_1$ at even stages, for prefixes
as well as for logarithmic prefixes. These latter weights
form a Reiter sequence and give the same first law $\nu$
by Abel summation. At odd stages use, for example, a product
joining to continue the name, still protecting its old rows
up to the cut. This realizes every member of $K_1(z)$
along subsequences in both schemes. A logarithmic prefix
limit is also a harmonic window limit, by deleting the
first term.

\subsect{Which upper bounds survive}
For a test before stage $l$ write
$u_{l,i}=\|\E(v_0^f\mid\cA_i)\|_1$ using its current
reading. Then $u_{l,0}\le u_{l,1}$. On all ranges
$P_l\le n\le P_{l+1}$ the argument of
Section~\ref{sec:assembly} remains valid with the larger
coefficient $u_{l,1}$. Whenever the new estimate is used,
its coefficient is at most $u_{l+1,1}$, which differs from
$u_{l,1}$ by at most $2k_l\eta_l$ for these tests. This
proves the uniform upper inclusion in $K_1(z)$ for every
prefix limit and for all harmonic windows.

For odd $l$ the smaller coefficient $u_{l,0}$ survives on
the entire range
\begin{equation}\label{eq:smallband}
                        P_l\le n<H_{l+1}.
\end{equation}
Indeed each portion of a new proposal, of the common chain
or of the freshly sampled part of a special name of length
$\le n$ meets at most two blocks of lengths $H_{l+1}$ or
$H_{l+1}+1$. Each such block is a true old segment repaired
with the old reserve. The protected prefix of a special
name uses the odd stage estimates too. The portions retained
by the backwards rule and the extra suffixes are old names
and reserve segments. There are absolutely boundedly many
pieces, since proposals have length at least $P_{l+1}$
and the inserted chains are separated. Hence only the
old estimates are used on \eqref{eq:smallband}, with the
same $n$ on every piece. Later stages add at most the
single cut justified in Section~\ref{sec:plan}. There is
no need to bound $u_{l+1,1}$ by $u_{l,0}$.

As a result \eqref{eq:target} holds with $\cA_0$ for all
limits taken along the odd $P_l$, uniformly over the second
origins. It holds also for logarithmic prefixes ending at
$N_l=\lfloor H_{l+1}/2\rfloor$. By \eqref{eq:longgap}
the sites before $P_l$ have total normalized logarithmic
weight $o(1)$, and partial summation on $[P_l,N_l]$ uses
only prefix lengths controlled in \eqref{eq:smallband}
apart from a bounded boundary term before normalization.
Thus all limits along these particular lengths belong to
$K_0(z)$. This proves the upper restriction on convergent
joint laws. It also restricts convergent \emph{scalar}
averages, since one can take a joint subsequential limit
at these lengths even when the full joint law does not
converge.

The upper restrictions at these lengths and at all lengths
give the two upper bounds in \eqref{eq:low} and
\eqref{eq:high}, respectively, by compactness. Sampling
a maximizing member of $K_0(z)$ gives the lower bound in
\eqref{eq:low}. The one orbit of $y_*$ gives the lower
bound in \eqref{eq:high}. The argument also works for
absolute values. Convexity of $K_0(z)$ gives the assertion
about the full interval of scalar limits.
\end{proof}

For instance the set of subsequential limits of $M_N(F)$
is the closed interval between the two right sides of
\eqref{eq:low} and \eqref{eq:high}. Indeed consecutive
maxima differ by at most $2\|F\|_\infty/(N+1)$. The same
argument works for logarithmic prefixes with their
corresponding bound on the increments.

\section{Alphabet size and orthogonality}\label{sec:alphabet}

\subsection{Extensions that preserve the measured system}

Let $\pi:V\to Y$ be a continuous factor map between strictly
ergodic systems, and assume it is an isomorphism for their
unique measures. All conclusions of Theorems~\ref{th:joining} and~\ref{th:alternate}
pass from $Y$ to $V$, with the model isomorphism composed
with the measured inverse of $\pi$. Indeed any invariant
joining on $Z\times Y$ has a unique invariant lift to
$Z\times V$. Its second marginal must be the unique law
on $V$, and the measured inverse determines it almost surely.
Thus for fixed points $z,y$ one may take \emph{any} point
of the fibre over $y$. Along any subsequence yielding a
specified joint limit, compactness and uniqueness of the lift
force the corresponding joint limit upstairs. The choice of
lift of the point works for all such assertions simultaneously.
Projecting empirical measures proves the upper restriction
even for moving origins.

If $T$ is an automorphism, take the natural extension of
the model. It is strictly ergodic by uniqueness of the
invariant lift and full support. A finite set of open
requirements on an orbit reduces to an open condition
at its earliest coordinate. The time-zero projection is a
measured isomorphism since the original measured system is
invertible.

\begin{cor}\label{cor:alphabet}
If $T$ is an aperiodic ergodic automorphism of finite
entropy $h$, all the conclusions of
Theorem~\ref{th:joining}, or of Theorem~\ref{th:alternate}, can be obtained on a two-sided
subshift on $b$ letters whenever $h<\log b$.
\end{cor}

\begin{proof}
Apply Burguet's embedding theorem
\cite[Main Theorem, pp.~5--6]{Burguet} to the invertible
model just obtained. It has the small boundary property,
since one can take balls with boundary null for the only
invariant measure. Its topological entropy is $h$ by the
variational principle \cite[Chapter~8]{Walters}.
It is asymptotically $h$-expansive by unique ergodicity
and finite entropy, as noted in \cite[p.~6]{Burguet}
using the tail variational principle. Minimality and
aperiodicity exclude periodic points, so the periodic
point count and asymptotic periodic expansiveness conditions
are automatic. Burguet gives an equivariant Borel embedding
in the full $b$-shift. Its inverse extends to a continuous
factor on the closure of the image, and the invariant laws
on that closure are precisely the images of the invariant
laws below. Restrict to the support of its unique law.
This is a strictly ergodic subshift. Its compact image
below contains the support of the original law, and the
projection is a measured isomorphism. Apply the preceding
argument.
\end{proof}

This completes Theorem~\ref{th:main}. Its proof used only
the joining conclusions, and thus applies to these models
without alteration. Conversely a strictly ergodic aperiodic
subshift on $b$ letters omits some word of length $r$,
so its entropy is at most $r^{-1}\log(b^r-1)<\log b$
by using disjoint blocks of length $r$. For endomorphisms
even finite entropy does not guarantee a one-sided model
on a finite alphabet. The one-sided shift on $b$ letters
has conditional measures on inverse fibres supported on
at most $b$ atoms. The one-sided independent shift with
letter probabilities $2^{-j}$, $j\ge1$, has finite entropy
and infinitely many such atoms. This property of the
disintegration is preserved by measured isomorphism.

\subsection{What every model must do}

For a bounded sequence $a$ let $z$ be the corresponding
point of the one-sided shift on its compact alphabet, with
$z_i=a(i+1)$. We state the result for real sequences and
use $\pi_0$ for the coordinate at zero.

\begin{cor}\label{cor:every}
For an aperiodic ergodic endomorphism $T$ and a fixed
Reiter sequence $\ww$, the following are equivalent.
\begin{enumerate}
 \item For every $\nu\in V_{\ww}(z)$, every joining
 $\theta\in J(\nu,m)$ and bounded measurable $g$,
 $\int\pi_0 g\dd\theta=0$.
 \item In every uniquely ergodic model $(Y,S)$ of $T$,
 for every continuous $f$, uniformly in $y$,
 \[
            \sum_i w_j(i)a(i+1) f(S^iy)\ra0.
 \]
 \item The same convergence holds pointwise in every
 strictly ergodic model of $T$.
\end{enumerate}
\end{cor}

\begin{proof}
For the first implication take a subsequential limit of
empirical measures with variable second origin. It is a
joining by \eqref{eq:reiter} and unique ergodicity. The
second implication is immediate. For the last use part
\ref{it:many} of Theorem~\ref{th:joining} with the whole
factor and approximate a bounded measurable observation
in $L^1$ of the model law.
\end{proof}

One can equally well use complex sequences and observations
or require the observations in all three assertions to have
mean zero under the second marginal. In the latter case
subtract the mean after continuous approximation.

\subsect{Allowing all isomorphism classes}
For the comparison in \cite[Remark~5.3]{GLR}, on ordinary
prefixes the equivalence of orthogonality to all uniquely
ergodic systems and to all strictly ergodic systems already
follows from Weiss's approximation result, in the form of
\cite[Theorem~1.6]{CDS}. Indeed the name of a continuous
observation in a uniquely ergodic system is generic for
an ergodic law. Quantizing on sets with null boundaries
gives a finite-valued generic name arbitrarily close in
uniform norm. Approximate it in Besicovitch distance by
strictly ergodic names. The error in the correlation with
a bounded weight is bounded in upper limit by that distance
times the bound on the weight. For centred tests subtract
the mean again, at most doubling the error. See also
\cite[Theorems~1.7 and~4.2]{CDS} for the formulation in
terms of correlations. This approximation need not preserve
the prescribed measured system.

Corollary~\ref{cor:every} fixes the isomorphism class and
allows an arbitrary Reiter sequence. For instance, on the
whole class of zero entropy systems one can test just strict
models pointwise to obtain the joining condition for every
ergodic zero entropy partner.
To include a periodic partner, take its product with an
irrational rotation. The product is aperiodic and ergodic,
since the power of the rotation by the period is ergodic.
Extend any joining by the independent rotation and apply
Corollary~\ref{cor:every}.

On prefixes it follows that any bounded sequence orthogonal
pointwise to all strict zero entropy systems has, in each
ergodic isomorphism class, a strict model uniformly orthogonal
to it. Use the Pinsker factor in \ref{it:upper} and apply
the joining condition to this factor, a zero entropy
automorphism. The conclusion holds simultaneously for any
fixed countable list of such sequences. Periodic classes
are immediate. In the particular case of an aperiodic
system with trivial Pinsker factor, every limiting joining
in \ref{it:upper} is the product. Thus for any given
reference points the centred tests in this model are
uniformly uncorrelated even if the points have no limiting
law. This last claim concerns the prescribed countable list.

\section{Why the model depends on the first point}\label{sec:avoid}

Genericity of the first point is enough when we can choose
the model afterwards. We finish with the reverse order of
choices. For an unrestricted choice of a weight avoiding
a uniquely ergodic system see \cite[Theorem~1.3]{FFRS}.
One may even avoid a countable collection by taking a circle
frequency outside all their point spectra, as in the
obstruction to Bohr chaos in \cite[Theorem~2.4]{Tal}.
Here we prescribe the entire limiting law of the point
whose orbit is to be independent of those systems.

For this argument we need the following shadowing property of $(Z,D)$. Given a concatenation $(z_i)$ of true
orbit segments of lengths tending to infinity, there is
$z\in Z$ such that
\begin{equation}\label{eq:shadow}
         \frac1{|I|}\sum_{i\in I}d(D^iz,z_i)\ra0
\end{equation}
along its consecutive segments $I$. The full shift has the
property by concatenating words and ignoring a fixed number
of sites at each end for any required precision. It holds
more generally under weak specification by
\cite[Lemma~2.4]{D}, which gives shadowing on a suffix of
each piece of relative length tending to one.

\begin{thm}\label{th:avoid}
Let $(Z,D)$ have property \eqref{eq:shadow} and let $\nu$
be any invariant probability, possibly nonergodic. Fix
countably many uniquely ergodic systems $(Y_l,S_l,\kappa_l)$
and countably many Reiter sequences. There is one $z\in Z$
such that for every listed $\ww$, every $l$ and every
$F\in C(Z\times Y_l)$,
\begin{equation}\label{eq:avoid}
 \sup_{y\in Y_l}\abs{\sum_i w_j(i)F(D^iz,S_l^iy)
                              -\int F\dd(\nu\otimes\kappa_l)}
                                                          \ra0 .
\end{equation}
\end{thm}

\begin{proof}
The idea is to use a long periodic approximation to $\nu$
whose prime period makes it hard for the other systems to
detect its phase. On $L^2(\kappa_l)$ let $Vf=f\circ S_l$.
For prime $p$ put $E_p=\ker(V^p-I)\ominus\C 1$. These
spaces are pairwise orthogonal. On $\ker(V^p-I)$ the
isometry is unitary of finite order. Distinct primes have
only the eigenvalue one in common, and its eigenspace
consists of constants by ergodicity. Thus for any centred
$f$ we have $\sum_p\|P_{E_p} f\|_2^2\le\|f\|_2^2$.

For any joining $\eta$ of the $p$-cycle with $\kappa_l$,
and any function $a$ on that cycle bounded by one,
\begin{equation}\label{eq:prime}
               \abs{\int a(t)f(y)\dd\eta(t,y)}
                                           \le\|P_{E_p}f\|_2 .
\end{equation}
Indeed we can replace $f$ by the average of $V^{rp}f$ for
$0\le r<M$, and these averages converge in $L^2$ to the
projection. At a fixed $p$, the same bound with any positive
slack holds for orbit averages on all sufficiently long
intervals for continuous $f$, uniformly in the initial phase
and $y$. Otherwise take a joint empirical limit. Both marginal
laws are forced by unique ergodicity, and the unit ball on
the cycle is compact.

Fix countable dense test lists in the unit balls for the
individual spaces. At stage $k$ take a prime $p_k$ so large
that the projections for the first $k$ centred tests in the
first $k$ systems all have norm at most $1/k$. Construct a
word of $p_k$ points of $Z$, made of true orbit pieces of
lengths from $k$ to $2k$, whose means for the first $k$
tests on $Z$ differ from their $\nu$-integrals by at most
$1/k$. Indeed divide into pieces of length $k$ with the
remainder attached to the last piece and choose their
initial points independently with law $\nu$. The variance
of each mean is at most $2k/p_k$ and its expectation is the
desired integral. We can take $p_k>2k^4$.

Periodically repeat this word. Choose an increasing length
$H_k$ divisible by $p_k$ and so large that the empirical
form of \eqref{eq:prime} has slack $1/k$ for all the tests
above. For $a$ take the value of the corresponding test
on the word in $Z$. It follows that on each $H_k$-interval
the averages of the uncentred product tests differ from
their product integrals by at most $3/k$, uniformly in the
second origin.

Truncate the weights as in Section~\ref{sec:weights}.
Choose increasing indices $n_k$ with
$H_k\delta(w_j)\le1/k$ for $j\ge n_k$ for each of the
first $k$ sequences. Fill the half-line in successive finite
stages. At stage $k$ use a positive number of $H_k$-intervals
with the periodic word, continuing beyond all supports
with $j<n_{k+1}$ in the first $k$ sequences. For
$n_k\le j<n_{k+1}$ the weights in each fixed sequence on
the list, once included, can be flattened on the successive
intervals at cost at most $1/k$. A fixed initial segment
has vanishing mass. The product estimates therefore hold
in the limit for the specified concatenation. Apply
\eqref{eq:shadow} to the original pieces of lengths between
$k$ and $2k$. The mean shadowing error on each $H_k$-interval
tends uniformly to zero since it consists of whole pieces.
Uniform continuity and another use of flattening give
\eqref{eq:avoid} for the products. Finite linear combinations
are dense, proving the result.
\end{proof}

Take $\nu$ to be the two-sided fair shift law and include
prefixes. Whatever countable list of strictly ergodic models
of this measured shift we choose, there is a point with all
the Liouville word frequencies for which those models give
only product joint limits, even with varying origins. One
can do the same with the signed squarefree law. These points
need not be the arithmetic points. This shows exactly why
their word frequencies alone cannot force a particular
nonproduct joining in a model specified in advance.

\par
\subsect{Arithmetic input and assistance}
The ordinary Chowla theorem used in Section~\ref{sec:arith}
is due to Vojdanovski, with Codex \cite{V}. His paper uses
the Dirichlet case of \cite[Corollary~1.2]{OAI}. We also
checked the affine Liouville input in Lean~4.35.0 with the
compact GRH formalization from Alp\"oge's work with Claude
\cite{Alpoge}, as described in \cite[closing note]{Pouly}.
This check concerns the arithmetic input alone.
OpenAI Codex (GPT-6) provided substantial assistance with the
research, proofs, literature searches, writing, internal review
and preparation of the files. No part is claimed to have
been verified and understood by a human. The model constructions
and the other dynamical and coding arguments in this paper
have not been formally verified.

\end{document}